\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{22,65,109}
\definecolor{rust}{RGB}{154,64,26}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Entropy spectra and dimension thresholds for computably smooth dynamics},
 pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\I}{[0,1]}
\newcommand{\h}{h_{\mathrm{top}}}
\newcommand{\Comp}{\mathcal C}
\newcommand{\Right}{\mathcal R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,d}
\title{Entropy spectra and dimension thresholds\\
for computably smooth dynamics}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
On closed surfaces we compute the topological entropy of a smooth
diffeomorphism from the map and its derivatives of all orders.
The same holds for autonomous flows on closed three-manifolds,
including flows with equilibria. In both cases the spectrum for
computably smooth inputs is the set of nonnegative computable reals.
One more dimension gives every nonnegative right-computable real
and every nonnegative upper-semicomputable profile on a parameter
cube. We compute a scale for upper bounds and certify lower bounds
by crossings in a common time window. In dimension five we also
realize these profiles for the metric entropy of a fixed smooth
volume. For a fixed area-preserving torus family with polynomial-time
derivatives, approximating entropy to \(n\) bits at exact dyadic
parameters is \(\mathrm{NEXP}\)-hard. We compute entropy on bounded
full orbits of real generalized H\'enon maps even at zero Jacobian
and prove the large-parameter estimate \(\log(4|k|)+O(1/|k|)\) for
the standard map with forcing \(k\sin(2\pi y)\).
\end{abstract}

\section{Introduction}

Milnor~\cite{Milnor} asked whether one can compute the topological
entropy of a surface diffeomorphism to prescribed accuracy and
whether one can do so in a reasonable time. The first question
turns on dimension. Even where the answer is positive, the cost
of a single iteration can tell us very little about the cost of
computing entropy.

Fix a nonempty closed computably smooth \(d\)-manifold \(M\).
Let \(\Comp\) and \(\Right\) denote respectively the nonnegative
computable and right-computable reals, all finite. A real \(r\) is
computable if an algorithm produces rational approximations with error
at most \(2^{-n}\) on input \(n\). It is right-computable if one can
enumerate its strict upper cut \(\{q\in\Q:r<q\}\), equivalently if
it is the limit of a computable decreasing sequence of rationals,
with no rate required. Entropy uses natural logarithms and, for
flows, the time-one map.

\begin{theorem}[Dimension thresholds]\label{thm:spectra}
The spectra of topological entropy on \(M\) are as follows.
\[
\begin{array}{lcccc}
\toprule
 & d\le 1 & d=2 & d=3 & d\ge 4\\
\midrule
\textnormal{Computably smooth diffeomorphisms} & \{0\} & \Comp & \Right & \Right\\
\textnormal{Computably smooth autonomous flows} & \{0\} & \{0\} & \Comp & \Right\\
\bottomrule
\end{array}
\]
From a smooth name one can compute entropy from above in every entry
and from both sides in the \(\Comp\) entries. All values occur with
support in any prescribed coordinate ball.
\end{theorem}

For an ergodic measure of positive entropy in the \(\Comp\) entries,
expansion, contraction and, for flows, the flow direction exhaust
the tangent space almost everywhere. One more coordinate suffices
to control which fibers can carry recurrent orbits.

\subsection{Effective data and parameter families}

Throughout, smooth means \(C^\infty\) unless a lower regularity is specified.
A \emph{smooth name} gives uniform approximations in charts to the map
or vector field and all its derivatives, uniformly in the order
(Section~\ref{sec:upper}). We call an object \emph{computably smooth}
if it has a computable smooth name. A uniform algorithm can also use a
name as an oracle, for instance when some coefficients are arbitrary
real numbers. For a vector field \(V\) with flow \(\phi\), write
\(\h(V)=\h(\phi^1)\).

For example, if \(W\subset\N=\{0,1,\ldots\}\) is computably enumerable
and undecidable, then
\begin{equation}\label{eq:cantor}
 r_W=1-\sum_{j\in W}2\cdot 3^{-j-1}\in\Right\setminus\Comp.
\end{equation}
Indeed, the two possible next Cantor intervals are separated by a gap,
so a computation of \(r_W\) would decide successive digits. Thus in each
\(\Right\) entry even a single system given by a program can have
noncomputable entropy.

The stronger realization statement concerns families. On a cube
\(P=\I^m\), an \emph{upper name} of \(u:P\to\R\) enumerates, uniformly
for \(q\in\Q\), relatively open rational boxes with union \(\{u<q\}\).
A function with a computable upper name is \emph{upper-semicomputable}.
We allow \(m=0\).

\begin{theorem}[Parameter families]\label{thm:profiles}
For diffeomorphisms in dimension \(d\ge3\) and autonomous flows in dimension
\(d\ge4\), the functions
\[
 t\longmapsto \h(F_t),\qquad t\longmapsto \h(V_t)
\]
obtained from jointly computably smooth families on \(P\) are exactly
the bounded nonnegative upper-semicomputable functions.
Uniformly from an upper name one can construct a realizing family
supported in a given coordinate ball. The diffeomorphisms come with a
jointly computably smooth isotopy from the identity in that ball.
\end{theorem}

For instance, a smooth one-parameter family can have zero entropy at
every computable parameter and entropy one on a set of Lebesgue
measure at least \(1/2\) in \(\I\) (Corollary~\ref{cor:invisible}).
In the \(\Comp\) entries of Theorem~\ref{thm:spectra},
jointly computably smooth families have computable continuous entropy
functions. This covers one of Milnor's test cases, the standard maps
\((x,y)\mapsto(y,2y-x+k\sin(2\pi y))\) on \(\T^2\), where
\(\T=\R/\Z\). His other test case lives on a noncompact surface.

\begin{theorem}[Real generalized H\'enon maps]\label{thm:henon}
Let \(H\) be a finite nonempty composition of maps
\[
                 (x,y)\longmapsto(y,p(y)-ax),
           \qquad a\in\R,\qquad \deg p\ge2 ,
\]
with real coefficients. Let \(K_H\) be the set of points admitting
a bounded two-sided orbit. Then \(K_H\) is compact, and
\(\h(H|_{K_H})\) is uniformly computable from the degrees and
Cauchy names of the coefficients and the parameters \(a\).
This includes zero Jacobian. We assign entropy zero to the empty set.
\end{theorem}

Here a two-sided orbit is a sequence \(z_i\), \(i\in\Z\), with
\(H(z_i)=z_{i+1}\). We use the supremum of entropy over compact
forward-invariant subsets of the plane. This equals \(\h(H|_{K_H})\)
and, for invertible \(H\), the entropy of the one-point
compactification. Thus Theorem~\ref{thm:henon} gives the upper
bounds requested in \cite[\S7, Question~29]{Henon}, including the
degenerate parameters allowed there. For a concrete numerical bound
Shmalo~\cite{Shmalo} treats the classical parameters on the maximal
invariant set of H\'enon's trapping quadrilateral.

Both searches use only forward maps. Finite orbit segments give
the upper bound. The same crossing test detects lower bounds from
surface dynamics at nonzero Jacobian and interval dynamics at zero.

\subsection{The cost of a prescribed error}

How expensive can the computation be in the \(\Comp\) entries?
We separate two sources of difficulty. The parameters may have
to be known very precisely. Even a short, exact parameter can
require a long computation.

A family has \emph{polynomial-time derivatives} if any mixed
derivative of the map or its inverse, including order zero, can be
approximated by a binary dyadic within \(2^{-p}\) in time polynomial
in \(p\) and the order. On bounded coordinate boxes we charge
\(\Theta(j+1)\) bit operations for a precision-\(j\) query and
reading its answer, a multiple of \(2^{-j}\) within \(2^{-j}\) of
the argument. This applies to coordinates and real parameters.
On a torus we use lifts.

\begin{theorem}[Cost on the two-torus]\label{thm:cost}
There are two fixed one-parameter families of area-preserving
diffeomorphisms with polynomial-time derivatives and the following
properties.
\begin{enumerate}
\item For a real-analytic family \(F_t\), \(0\le t\le1\), one has
\[
 \h(F_0)=0,\qquad
 \h(F_t)\ge\frac{\log 2}{40\log_2(1/t)}\qquad(0<t\le2^{-10}).
\]
To compute \(\h(F_t)\) within \(2^{-n}\) uniformly from an oracle
for \(t\), one must sometimes request \(\Omega(2^n)\) bits of \(t\).
\item For a jointly smooth family \(G_s\), the following problem is
\(\mathrm{NEXP}\)-hard. Given an \emph{exact} binary dyadic
\(s\in[0,1]\) and \(n\) in unary, distinguish
\[
             \h(G_s)=0\qquad\text{from}\qquad
             \h(G_s)\ge 4\cdot2^{-n}
\]
under the promise that one holds. The problem is already
\(\mathrm{NP}\)-hard when \(2^n=\Theta(\operatorname{len}(s))\), with \(\operatorname{len}\) the binary input length.
\end{enumerate}
\end{theorem}

Here \(\mathrm{NEXP}\) denotes nondeterministic exponential time.
We use polynomial-time many-one reductions.
An approximation within \(2^{-n}\) decides the promise problem by
comparison with \(2\cdot2^{-n}\). Every deterministic algorithm needs
\(2^{\Omega(n)}\) time on infinitely many inputs of length \(O(n)\).
A polynomial bound in input length and \(2^n\) would imply
\(\mathrm P=\mathrm{NP}\).
For algorithms restricted to local observations of the map,
even randomized algorithms need exponentially many queries in
\(2^n\) in the worst case (Corollary~\ref{cor:queries}).
Suspension gives the corresponding obstructions for smooth
nonsingular volume-preserving flows in dimension three
(Corollary~\ref{cor:costflow}).

The large-parameter regime of Milnor's standard family admits a
short computation. For a real-analytic one-periodic function \(V\),
put
\[
    S_{k,V}(x,y)=(y,2y-x+kV(y))\pmod 1,\qquad
    S_k=S_{k,\sin(2\pi\,\cdot)}.
\]

\begin{theorem}[Standard maps]\label{thm:standard}
For \(K=|k|\ge5\),
\begin{equation}\label{eq:std}
          \log(4K-6)\le\h(S_k)\le\log(4K+24).
\end{equation}
For each fixed nonconstant real-analytic \(V\) as above,
\begin{equation}\label{eq:variation}
       \exp(\h(S_{k,V}))=
            K\int_0^1 |V'(x)|\,dx+O_V(1)\qquad(K\to\infty).
\end{equation}
\end{theorem}

In particular, for a rational input \(k\) with \(K\ge12/\eps\)
and \(\eps=2^{-n}\), computing \(\log(4K)\) within \(\eps/2\) suffices
for absolute error \(\eps\). Indeed \eqref{eq:std} bounds the error
of the formula by \(6/K\). This takes polynomial time in the bit
length of \(k\) and \(\log(1/\eps)\). For a fixed \(k\) and arbitrarily
small errors we still have the general algorithm of
Theorem~\ref{thm:spectra}.

\subsection{Related work and contributions}\label{sec:related}

\paragraph{From continuous to smooth systems.}
In 2020 Gangloff, Herrera, Rojas and Sablik~\cite{GHRS} classified entropies
by the information needed to approximate a real number. For a
computable map on an effective compact set, entropy is
\(\Sigma_2\)-computable, a supremum of a uniformly right-computable
sequence. The inner approximation comes from finite subcovers.
The outer supremum lets the mesh tend to zero. Surjective computable
maps of Cantor space already realize every nonnegative finite value
in this class. An expansive system admits a generating cover, which
brings the bound down to right-computability (\(\Pi_1\)).
On the interval they obtain precisely the nonnegative left-computable
values (\(\Sigma_1\)), using horseshoes for the lower approximation.
In the logistic family they obtain computability as a function of
the parameter and the computable values in \([0,\log 2]\).

Our classification separates the roles of regularity and dimension.
Smoothness alone removes the outer supremum from the computation
of the upper cut in \emph{every} dimension, even on a negatively
given compact invariant set. The substitute for a generating cover
is a cover of an iterate, chosen afresh for each error.
We make the Yomdin--Buzzi reparametrization argument, as presented
by Burguet, Liao and Yang~\cite[\S3.1]{BLY}, effective.
The semialgebraic format bound
in~\cite[Theorem~1]{BN} guarantees termination of a search over real
closed fields for the requisite chart count. Invertibility and the
two critical dimensions enter on the lower side. They force a
one-dimensional stable direction and a one-dimensional unstable
direction for each positive-entropy ergodic measure, after removal
of the flow line when present. One dimension higher, the full
\(\Pi_1\) bound is attained on each manifold, even within one ball.

\paragraph{From symbolic descriptions to finite tests.}
Katok's horseshoe theorem~\cite{Katok} supplies the geometric
principle of approximating entropy by many hyperbolic returns.
For flows, Buzzi, Crovisier, Lima, Luo and Yang~\cite[Main Theorem]{BCLLY}
construct a suspension over a countable Markov shift for each threshold
\(\chi>0\), in any dimension and allowing singularities. Their coding
is finite-to-one on the regular symbolic set and covers almost every
point for every \(\chi\)-hyperbolic flow-invariant measure giving
zero mass to equilibria. They rescale the metric on the regular
locus by a smooth length scale comparable to the speed.
Li and Liu~\cite[Theorem~A]{LL} develop a related coding using
sections adapted to the local speed.

We use the speed scale for local maps near time one. Our geometric
step is to place exponentially many crossings in one transverse
square with a \emph{common short time window}. Its width stays below
the local separation of section hits, however long the excursion.
Intermediate visits are allowed. Ergodic measures of the time-one
map prove completeness, while the algorithm itself checks only
strict inequalities on finite orbit segments.

\paragraph{Which entropy function is prescribed?}
Lin and Tian~\cite[Theorem~1.1]{LT} prescribe the function
\(\mu\mapsto h_\mu(f)\) on a face of the invariant-measure simplex
of a single smooth diffeomorphism in dimension at least three.
They embed a minimal Toeplitz system in a horseshoe and use drift
in a circle coordinate to confine invariant measures to the
prescribed Cantor system and fixed points. The data are a compact
metrizable Choquet simplex and a bounded nonnegative affine upper
semicontinuous function on it.

We prescribe \(t\mapsto\h(F_t)\) on a cube of \emph{external
parameters}. As in Dahinden's discontinuity example~\cite[Example~2.2]{Dahinden},
drift can make entire fibers wander. Our surface algorithm identifies
the open set where fiber entropy exceeds the prescribed level.
We compute a smooth drift positive exactly there. Its zero set
retains a maximizing fiber without a computable choice of one.

\paragraph{Preserving volume.}
A nontrivial monotone drift rules out an invariant volume of full
support. We instead arrange cancellation over each revolution of
a circle. The stationary fibers contribute a maximum to topological
entropy and an integral to metric entropy. On a fixed five-manifold
we can thereby prescribe either profile (Theorem~\ref{thm:volume}).
Milnor's question about the metric entropy of area-preserving
surface maps remains separate.

\paragraph{Quantitative bounds.}
Oscillations of a separatrix produce small horseshoes in the study
of tail entropy~\cite{BLY}. We control both the number of crossings
and their common passage time to encode a computational search
in total entropy. For the standard map, Duarte~\cite[Theorem~A(4)]{Duarte}
obtained full shifts on \((4+o(1))k\) symbols as \(k\to+\infty\).
See also Knill~\cite{Knill} on lower bounds for twist maps.
Our upper bound counts all orbits, including passages through
critical regions, by complexifying a recurrence with two fixed
endpoints. This gives the total variation in \eqref{eq:variation}
with bounded additive error.

\subsection{Guide to the proofs}

Sections~\ref{sec:upper}--\ref{sec:applications} give the two searches
for a prescribed accuracy. The key estimate in the lower search
is \eqref{eq:sum}. Fixing a stable coordinate at one end and an
unstable coordinate at the other makes the accumulated timing
error summable. Sections~\ref{sec:realization} and~\ref{sec:volume}
then give the realization results.

Section~\ref{sec:cost} uses the crossing test of
Section~\ref{sec:cert} in reverse. A tiny perturbation creates
crossings near a saddle. Testing one point examines one computation
path, whereas entropy detects whether any path accepts.
Appendix~\ref{sec:evaluation} accounts for the cost of evaluating
the maps. The proof for the standard family in
Section~\ref{sec:standard} is independent of the other sections.

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Computing a scale for upper bounds}\label{sec:upper}

\subsection{Input data and cover tests}

Use a fixed effective finite atlas with compact coordinate boxes whose
interiors cover \(M\), slightly larger boxes in the same charts,
computably smooth transitions and a computably smooth Riemannian metric.
We use the associated computable distance and effective compactness.
In particular, finite nets at prescribed radii, a Lebesgue number for
the cover by box interiors and bounds for chart distortion on the larger
boxes are available. One can obtain the latter two by compact-cover tests
and bounds on the metric and its inverse. All coordinate boxes used for
computation have rational endpoints.

A smooth name supplies a continuous name of the map and, in local
coordinates, uniform approximations to every partial derivative on
compact subboxes mapped into a target chart. A continuous name here
allows uniform approximation on compact boxes, for example by rational
piecewise affine functions in coordinates. The admissible source boxes
can be enumerated by testing compact containment of the image.
These conventions apply also to vector fields, parameters and maps on
open sets. We use smooth extensions up to parameter faces.
Computable upper bounds for derivatives of every order on slightly
enlarged boxes, together with a continuous name, suffice as well.
Indeed, the next derivative bound controls the error of finite
differences, recursively on smaller boxes.

Two elementary operations will be used throughout. First, a strict
inequality between computable continuous functions on an effective
compact box is semidecidable, by uniform approximation. More generally,
containment of an effectively compact set in an enumerated open set
is semidecidable by searching for a finite subcover. Second, bounded
time flow maps of a smooth field on \(M\) have smooth names uniformly
in the field. On a compact chart box, speed and Lipschitz bounds on
a larger box give a time step staying in the chart on which Picard
iteration is a contraction. A finite cover allows a common step.
For derivatives of order \(j\) the variational equation is linear in
the order \(j\) unknown, with computable coefficients and forcing from
lower orders. Successive solution on bounded intervals computes all
space and parameter derivatives, and the equation gives the time
derivatives. The same argument works for compactly supported
time-dependent fields in a Euclidean box.

Let \(K\) be compact. A \emph{negative name} consists of an effective
compact enclosure \(X\) and an enumeration of \(X\setminus K\) as
relatively open. We can test \(K\subset U\) for open \(U\) by testing
\(X\subset U\cup(X\setminus K)\). In particular, emptiness of \(K\)
is semidecidable.

\begin{theorem}[Upper bounds on compact sets]\label{thm:upper}
Suppose \(f\) is smooth on an effectively open neighborhood of \(K\),
with \(f(K)\subset K\). On a fixed manifold as above, or in Euclidean
space, a smooth name of \(f\) and a negative name of \(K\) uniformly
enumerate the strict upper cut of \(\h(f|_K)\).
\end{theorem}

For a continuous self-map \(g\) of nonempty \(K\) let
\[
 d_n^g(x,y)=\max_{0\le j<n}\dist(g^jx,g^jy),\qquad
 B_n^g(x,s)=\{y\in K:d_n^g(x,y)<s\}.
\]
Write \(r_n(g,E,t)\) for the least number of open \(d_n^g\)-balls
of radius \(t\) centered in \(K\) covering \(E\subset K\). Define
\[
 T(g,s)=\lim_{t\downarrow0}\limsup_{n\to\infty}
 \frac1n\log\sup_{x\in K}r_n(g,B_n^g(x,s),t).
\]
If \(\mathcal U\) is a finite open cover of mesh less than \(s\), let
\(N_n\) be the least size of a subcover of
\(\bigvee_{j=0}^{n-1}g^{-j}\mathcal U\). Then
\begin{equation}\label{eq:cover}
 H(g,\mathcal U)=\inf_{n\ge1}\frac{\log N_n}{n}
 \ \le\ \h(g)\ \le\ H(g,\mathcal U)+T(g,s).
\end{equation}
Indeed, \(N_{n+k}\le N_n N_k\), so the infimum is a limit.
The first inequality follows from the open-cover definition of entropy.
For the second, each nonempty member of the joined cover lies in a
single \(B_n^g(x,s)\), taking \(x\) in that member. Covering these
balls at radius \(t\) gives the bound by the spanning-set definition.

For an effective cover we can enumerate the successful finite
subcovers at every \(n\), since preimages of effectively open sets
are effectively open. Thus \(H(g,\mathcal U)\) is accessible from above,
as in~\cite{GHRS}. The main step is the following lemma.

\begin{lemma}[Choice of scale]\label{lem:scale}
From the data of Theorem~\ref{thm:upper} and a rational \(\eta>0\),
one can find \(p\ge1\) and a rational \(s>0\) with
\[
                     T(f^p|_K,s)<p\eta
\]
when \(K\ne\varnothing\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:upper} from Lemma~\ref{lem:scale}]
For each \(\eta=2^{-i}\) use the lemma and take a finite effective
cover of \(X\) of mesh less than \(s\). For \(g=f^p|_K\), whenever
\(b\ge1\) members of the \(n\)-fold join are certified to cover \(K\),
enumerate all rationals strictly larger than
\[
                         \frac{\log b}{pn}+\eta .
\]
By \eqref{eq:cover} and \(\h(f^p|_K)=p\h(f|_K)\), these numbers are
strict upper bounds and their infimum for fixed \(\eta\) is at most
\(\h(f|_K)+\eta\). Run all searches in parallel, including the test
for \(K=\varnothing\), which on success enumerates all positive
rationals.
\end{proof}

\subsection{A computable reparametrization count}

In dimension zero every map on a compact set has entropy zero.
For the rest of this section assume \(d\ge1\).
Use the maximum norm on coordinates and its multilinear operator
norms. On a closed cube, derivatives through order \(r\) are understood
as continuous extensions from the interior. The chain rule on faces
follows by first moving the argument into the interior by an affine
contraction and passing to the limit in the derivatives.

\begin{lemma}\label{lem:alg}
For \(d\ge1\) and \(r\ge2\) there is a computable integer \(C(d,r)\)
with the following property. For any polynomial \(Q:\R^d\to\R^d\) of
degree at most \(r\), the set
\[
                  E_Q=\{u\in\I^d:Q(u)\in[-2,2]^d\}
\]
is the union of the images of at most \(C(d,r)\) maps
\(\alpha:\I^d\to E_Q\) of class \(C^r\). All derivatives of orders
\(1,\ldots,r\) of \(\alpha\) and \(Q\circ\alpha\) have norm at most one.
\end{lemma}
\begin{proof}
Apply the Yomdin--Gromov algebraic lemma in the form of
\cite[Theorem~1]{BN} to
\[
 \big\{(u,(Q(u)+\mathbf 2)/4):u\in E_Q\big\}\subset\I^{2d},
 \qquad \mathbf 2=(2,\ldots,2).
\]
The format is bounded in terms of \(d,r\). The theorem supplies
semialgebraic parametrizations of uniformly bounded number and format.
Use order \(r+1\) on the open parameter cubes. The bounds on derivatives
through this order imply Lipschitz bounds through order \(r\), yielding
continuous extensions to the closed cubes. Their images remain in the
closed graph. Project to the first \(d\) coordinates and add dummy
variables if needed. A uniform affine subdivision absorbs the factorials
in the norm of~\cite{BN}, the change of norms and the range factor four.

Here is a way to compute a valid count even without a numerical format
bound. Try integers \(B=1,2,\ldots\). For each, decide whether for
\emph{every} coefficient vector of \(Q\) there exist at most \(B\)
such maps whose graphs have semialgebraic descriptions of format
at most \(B\). Use a finite list of Boolean formulas in boundedly many
sign tests of polynomials of bounded degree, with real coefficients
quantified after those of \(Q\). Include the case of zero maps.
Being graphs of total functions, taking values in \(E_Q\), and covering
\(E_Q\) are first-order conditions over the reals. So are existence and
bounds of the derivatives. Recursively express each partial derivative
by the difference-quotient limit on the interior and require continuous
extensions to the cube, agreeing with the graph in order zero.
Multilinear bounds quantify over vectors in the unit cube of the norm.
Real closed field quantifier elimination decides each trial.
The format bound above, including closure and projection by quantifier
elimination, ensures termination. Only the resulting integer is used.
\end{proof}

\begin{lemma}[Local orbit charts]\label{lem:local}
Let \(T_j:[-4,4]^d\to\R^d\), \(j\ge1\), be \(C^r\) with derivatives of orders
\(1,\ldots,r\) bounded by \(A\ge1\). Start with a \(C^r\) map
\(\sigma:\I^d\to[-1,1]^d\) whose derivatives of these orders are
bounded by one. Write \(\sigma_0=\sigma\) and
\(\sigma_j=T_j\circ\sigma_{j-1}\) wherever defined. The parameters
which stay in \([-1,1]^d\) through time \(n\) are covered by at most
\[
                        \big(D(d,r)A^{d/r}\big)^n
\]
images of maps \(\psi:\I^d\to\I^d\), with \(D(d,r)\) computable.
On each whole parameter cube the maps \(\sigma_j\circ\psi\),
\(0\le j\le n\), are defined and have first derivative bounded by one.
\end{lemma}
\begin{proof}
Maintain also that the last map takes values in \([-3,3]^d\) and
has derivatives through order \(r\), starting at order one, bounded
by one. This holds initially with the identity parametrization.
On a chart at step \(j\), form \(G=T_{j+1}\circ\sigma_j\circ\psi\).
Its \(r\)-th derivative has norm at most \(B_r A\), where \(B_r\)
is the number of partitions of an \(r\)-element set, by the chain rule.

Divide each side into \(m=\lceil(B_r^2 A)^{1/r}\rceil\) equal pieces.
After affine rescaling of a subcube back to unit parameters, the
\(r\)-th derivative is bounded by \(1/B_r\). Write the rescaled map
as \(Q+R\), taking the Taylor polynomial of degree \(r-1\) at the
center. Taylor's inequality for each derivative, in the maximum norm,
gives \(\|D^iR\|\le 1/B_r\) for \(0\le i\le r\).
Every parameter still required lies in \(E_Q\).
On each chart \(\alpha\) of Lemma~\ref{lem:alg}, the derivatives of
\(R\circ\alpha\) through order \(r\) have norm at most one by the same
partition bound. Thus \((Q+R)\circ\alpha\) takes values in \([-3,3]^d\)
and its positive-order derivatives are bounded by two.
Halving the parameter sides restores the bound one. All earlier
first-derivative estimates persist under these compositions. The
number of new charts per old one is at most \(2^d m^d C(d,r)\), as
claimed.
\end{proof}

\subsection{Passing to a long iterate}

\begin{proof}[Proof of Lemma~\ref{lem:scale}]
Take a rational \(L\ge2\) bounding \(\|Df\|\) on a compact neighborhood
of \(K\) in the Riemannian norm. Such a neighborhood can be found by
covering \(K\) by finitely many box interiors with closures in the
domain. For \(g=f^p\), invariance gives \(\|Dg_x\|\le L^p\) on \(K\).
In recentered source and target coordinates write
\[
 G_x(v)=\xi_{gx}\big(g(\xi_x^{-1}(\xi_x(x)+v))\big)-\xi_{gx}(gx).
\]
Here \(\xi_x\) is any one of the fixed charts with \(x\) in its compact
core. Thus \(G_x(0)=0\) and
\(\|DG_x(0)\|\le C_0 L^p\) for a fixed computable \(C_0\ge1\).
Only the charts at the two ends enter \(C_0\).

For fixed \(p,r\) we can bound the derivatives of \(G_x\) through
order \(r\) on a common neighborhood of zero. To see this, enumerate
source boxes with enlarged closures on which the first \(p\) steps
are defined in specified charts and the last image is compactly
contained in a target chart. For each pair of source and target cores
cover the set of \(x\in K\) in the first core with \(gx\) in the second.
This set has a negative name relative to \(K\), since failure of either
core condition is open there. Take a finite subcover by the smaller
boxes. Their enlargement margins and derivative bounds on the larger
boxes suffice. Equivalently one can work with the compact graph of
the \(p\)-step orbit in these charts. In Euclidean space no chart
changes are needed.

Choose \(b>0\) rational so small that
\[
                       T_x(v)=b^{-1}G_x(bv)
\]
is defined on \([-4,4]^d\) with derivatives of orders \(2,\ldots,r\)
bounded by one. The factors are \(b^{i-1}\) in order \(i\).
The second derivative controls the variation of the first, so the
bound \(A=(C_0+4)L^p\) works in Lemma~\ref{lem:local}. Compute a rational
\(s>0\) such that the physical \(s\)-ball at each \(x\) lies in the
chosen chart with rescaled coordinates in \([-1/2,1/2]^d\).
The fixed chart margins and distortion bounds suffice.

Apply Lemma~\ref{lem:local} along \(x,gx,\ldots,g^{n-1}x\), starting
with a translation of \(\I^d\) onto \([-1/2,1/2]^d\).
Use \(T_{g^jx}\) for the step from \(g^jx\) to \(g^{j+1}x\), with
the same chart at the end of one step and the start of the next.
In fact, a point in \(B_n^g(x,s)\) has successive rescaled coordinates
in \([-1/2,1/2]^d\), and recentering makes consecutive coordinates
related by exactly these \(T_{g^jx}\). The lemma therefore represents
all such points after \(n-1\) steps. For \(t>0\), a grid on
each final parameter cube of mesh less than \(t/(C b)\), for a fixed
chart distortion bound \(C\), gives \(d_n^g\)-diameter less than \(t\)
among the points of this ball in any one cell. Indeed, all coordinate
histories are 1-Lipschitz on the parameter cube. Choose one actual
point per occupied cell. The grid size is independent of \(n\), giving
\[
 \frac{T(g|_K,s)}p\le
 \frac d r\log L+
 \frac{\log D(d,r)+(d/r)\log(C_0+4)}{p}.
\]
Choose \(r\) first to make the first term less than \(\eta/2\), then
\(p\) to do the same for the second. Only now compute the neighborhoods,
\(b\) and \(s\). The choices of points in occupied cells were used solely
to prove the inequality.
\end{proof}

\section{Finite tests for lower bounds}\label{sec:cert}

We describe a test in a square, then specify the map to be tested.
The square will lie in the surface itself or in a transverse section.
The crucial feature for flows is that the elapsed time may vary across
the square.

\subsection{The crossing test}

Use coordinates \((s,u)\) with \(s\) vertical and \(u\) horizontal.
In \(D=[-a,a]^2\), take \(N\ge2\) disjoint closed strips
\[
 S_i=\{(s,u):|s|\le a,\ \ell_i(s)\le u\le r_i(s)\},
 \qquad -b<\ell_i(s)<r_i(s)<b,\qquad 0<b<a,
\]
with continuous sides. Suppose \(P\) maps their union continuously
into a larger coordinate square \(D^+\) containing \(D\) in its
interior. Require
\begin{equation}\label{eq:cross}
 |s(Px)|<a\quad(x\in S_i),\qquad
 u(P(s,\ell_i(s)))<-b,\quad u(P(s,r_i(s)))>b,
\end{equation}
allowing the last two inequalities with left and right interchanged
independently on each strip.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,>=Latex,font=\small]
\foreach \x in {0,6.4}{
 \begin{scope}[xshift=\x cm]
 \draw[ink!65] (-1.65,-1.65) rectangle (1.65,1.65);
 \draw[densely dashed,black!60] (-1.12,-1.65)--(-1.12,1.65)
    (1.12,-1.65)--(1.12,1.65);
 \foreach \u in {-.71,.55}{
  \begin{scope}[xshift=\u cm]
  \path[draw=ink,fill=ink!12] (-.16,-1.65)
  .. controls (.13,-.6) and (-.38,.6) ..(-.14,1.65)
  --(.18,1.65) .. controls (-.06,.6) and (.45,-.6) ..(.16,-1.65)--cycle;
  \end{scope}}
 \node[below] at (-1.12,-1.65) {\(-b\)};
 \node[below] at (1.12,-1.65) {\(b\)};
 \end{scope}}
\node[above] at (-.71,1.65) {\(S_1\)};
\node[above] at (.55,1.65) {\(S_2\)};
\draw[rust,very thick] (-.875,.02) --(-.555,.02);
\draw[ink,->,thick] (2.05,0) -- node[above] {\(P\)} (4.32,0);
\begin{scope}[xshift=6.4cm]
 \draw[rust,very thick] (-1.47,-.37) .. controls (-.55,.72) and (.59,.14).. (1.46,.38);
 \fill[rust] (-1.47,-.37) circle (1.8pt) (1.46,.38) circle (1.8pt);
 \node[above] at (0,1.65) {\(D\)};
\end{scope}
\end{tikzpicture}
\caption{A path across one strip has an image crossing every strip.
Only the two dashed lines have to be passed. The image may leave
the square horizontally.}\label{fig:cross}
\end{figure}

The image of a path joining the two sides inside \(S_i\) contains
a subpath joining the sides inside any specified \(S_j\).
For an image running left to right, take the first zero of
\(u-r_j(s)\) and the last preceding zero of \(u-\ell_j(s)\).
Between the two, both strip inequalities hold. Reverse the path
for the other orientation. Restricting the original path successively
to closed subintervals realizes each word of length \(m\) as an
itinerary for \(P\).

For a continuous surface map use \(P=f^k\), \(k\ge1\), in the
square coordinates. The compact set \(\Lambda\) of points whose
forward \(P\)-orbits stay in the strips realizes every one-sided
word. This follows by compactness from realization of the finite
prefixes. The itinerary is continuous since the strips are compact
and disjoint. It gives a factor onto the full one-sided \(N\)-shift.
Consequently \(L=\bigcup_{i=0}^{k-1} f^i\Lambda\) is compact and
forward invariant under \(f\), with
\begin{equation}\label{eq:mapbound}
       \h(f|_L)=\frac1k\h(f^k|_L)
           \ge\frac1k\h(P|_\Lambda)\ge\frac{\log N}{k}.
\end{equation}
In particular the certificate remains valid for a noninvertible
map of the plane when entropy is taken over compact forward-invariant
sets.

\subsection{A short window for flows}

Let \(D^+\) be a compact transverse square inside a flow box.
Take \(\Delta>0\) such that any two distinct times at which an orbit
meets \(D^+\) differ by more than \(\Delta\).
Choose a window
\[
                     I=[T_-,T_+]\subset(0,\infty),
               \qquad T_+-T_-<\Delta .
\]
Require each \(x\) in the strips to hit the interior of \(D^+\)
at a time \(\tau(x)\in\operatorname{int} I\). The hit is unique
within \(I\), and transversality gives continuous maps \(\tau\) and
\(P(x)=\phi^{\tau(x)}x\). Use this \(P\) in \eqref{eq:cross}.

\begin{lemma}[Synchronization of hits]\label{lem:sync}
A successful window test gives \(\h(\phi^1)\ge\log N/T_+\).
\end{lemma}
\begin{proof}
Choose \(\delta>0\) with \(|I|+2\delta<\Delta\). By the flow box and
the margin of \(D\) in \(D^+\), if a point is sufficiently close to
\(x\in D\), its orbit meets \(D^+\) at some signed time in
\((-\delta,\delta)\). By
decreasing the proximity radius we can make that hit closer to \(x\)
than the minimum distance between different strips.

Take points \(x,y\) realizing words of length \(m\), and write
\(t_j(x),t_j(y)\) for their designated hit times, starting at zero.
Suppose the orbits remain within this proximity radius at equal
times through \((m-1)T_+\). The initial symbols coincide.
For \(1\le j<m\), at time \(t_j(x)\) we obtain a hit of
the \(y\)-orbit at some \(t'\) with \(|t'-t_j(x)|<\delta\).
If the preceding designated times differ by less than \(\delta\),
then
\[
              |t'-t_j(y)|<2\delta+|I|<\Delta ,
\]
since both designated increments are in \(I\). Hence \(t'=t_j(y)\).
The hit is in the same strip as the \(j\)-th hit of \(x\) and the
time difference is again less than \(\delta\). Induction identifies the symbols at every
position. Other visits between designated hits have no effect.

Consequently the \(N^m\) distinct words give separated orbits in
continuous time. Uniform continuity of \(\phi^t\) for \(0\le t\le1\)
gives separation at a fixed smaller distance for the time-one map
in at most \(\lceil(m-1)T_+\rceil+1\) observations. Taking the
growth rate proves the assertion.
\end{proof}

\subsection{What the algorithm checks}\label{sec:search}

Use rational affine coordinates in a background chart, including
a third coordinate \(w\) for flows, with the section given by \(w=0\).
Enumerate rational sizes, rational piecewise linear sides, and the
integer iterate or rational window data. All coordinate domains
have a collar in the background chart. For a map, test that the image
of each strip lies in the interior of \(D^+\) and satisfies
\eqref{eq:cross}. A strip is parametrized by a compact rectangle
using affine interpolation between its sides. All image tests are
strict comparisons on effective compact sets. They use only the
continuous name of the map.

For a flow, test \(Vw>0\) throughout a compact coordinate box around
\(D^+\), and that trajectories from \(D^+\) stay in its interior
for \(0\le t\le\Delta\). This proves the required separation of hits.
To find the long hits, cover each strip parameter rectangle by
finitely many rational subrectangles. On each give a closed rational
time interval inside \(\operatorname{int} I\). Test that throughout
this interval the trajectory lies in the box with transverse coordinates
in the interior of \(D^+\), and that \(w\) is strictly negative and
strictly positive at the respective ends. Such local brackets exist
around each transverse hit and a finite collection suffices by
compactness. They compute each hit by successively searching for
shorter sign brackets. On overlaps the answers agree by uniqueness.
This permits the remaining strict tests on \(P\), including on the
strip sides. All these searches can be run in parallel.

In using this enumeration it suffices to produce real affine charts
and continuous strip sides with the stated strict margins. Indeed,
compactness preserves the tests under small perturbations of the data.
For flows first take a finite cover by brackets with slack as above.
Transversality then gives uniform convergence of the hit coordinates
as the section and starting points vary. Rational affine charts and
piecewise linear sides approximate the data, preserving the tests.
Thus neither an invariant point nor a stable direction needs to be
computed.

\section{Why the finite tests recover all the entropy}\label{sec:segments}

We now prove the geometric assertion behind the search. Its proof
uses measurable choices, but its conclusion involves only the strict
inequalities of Section~\ref{sec:cert}.

\begin{proposition}[Approximation by crossings]\label{prop:crossings}
Let \(f\) be a \(C^{1+\alpha}\) surface diffeomorphism, \(0<\alpha\le1\),
or the time-one map of a smooth flow on a closed three-manifold.
Let \(\mu\) be an ergodic \(f\)-invariant probability of positive entropy,
with compact support. The surface may be open.
For every \(0<\eta<h_\mu(f)\) there are \(c>0\) and arbitrarily large
integers \(n\) with at least
\[
                         c\exp\big(n(h_\mu(f)-\eta)\big)
\]
disjoint strips passing the crossing test for \(f^n\) in the surface
case, or the flow test with window \([n-\delta,n+\delta]\) in the flow
case. The constant \(\delta>0\) is independent of \(n\) and may be
taken arbitrarily small. The tests can be realized with rational data.
\end{proposition}

The task is to convert a returning segment of the reference
orbit into a whole strip of initial conditions. We first work in
charts moving with the segment. The stable coordinate can be
prescribed at the start and the unstable coordinate at the finish.
The other endpoint coordinates are then small. To turn this into a
crossing, the two prescriptions must be made in a \emph{single}
chart shared by all segments. For a flow there is one further
issue. Section hits occur at perturbed times, whereas the entropy
count uses separation at integer times. We track both times before
choosing the size of the common square.

\subsection{Two-dimensional local maps}

We put both problems into the same coordinates. At a surface point
\(y\in\supp\mu\) use an exponential chart \(E_y\) at \(y\) and set
\(p_y=E_{fy}^{-1} f E_y\) near zero. On a compact neighborhood of
the support the maps have uniform \(C^{1+\alpha}\) bounds on a common
disk and uniformly bounded inverse derivatives at zero. In the flow
case this uniformity requires a change of scale.

\begin{lemma}[Sections at the scale of the speed]\label{lem:speed}
Write \(v(y)=\|V_y\|\) and \(N_y=V_y^\perp\) at a regular point.
Set \(E_y(z)=\exp_y(v(y)z)\) for \(z\in N_y\). On a disk of fixed
radius about zero there are maps \(p_y:N_y\to N_{fy}\) and time
corrections \(\theta_y\), defined locally by
\begin{equation}\label{eq:scaled}
 \phi^{1+\theta_y(z)}E_y(z)=E_{fy}(p_y(z)),\qquad
 p_y(0)=0,\quad \theta_y(0)=0.
\end{equation}
They have uniformly bounded \(C^2\) norms there, and \(D_0p_y\)
has uniformly bounded inverse. In particular
\(|\theta_y(z)|\le C|z|\), independently of the speed.
\end{lemma}
\begin{proof}
For bounded \(t\) the identity \(D\phi^t V_y=V_{\phi^t y}\) and the
derivative bounds for both time directions give
\(v(\phi^t y)\asymp v(y)\). Consider
\[
 G_y(z,t)=\frac{1}{v(fy)}\exp_{fy}^{-1}
                    \big(\phi^{1+t}(\exp_y(v(y)z))\big).
\]
Before division the displacement is at most
\(C v(fy)(|z|+|t|)\), by the Lipschitz bound for \(\phi^{1+t}\) and
integration along the central orbit. Thus a uniform small domain
works in exponential charts. Each spatial differentiation of the
inner argument supplies a factor \(v(y)\). The first and second pure
time derivatives before division are \(O(v(fy))\), since they contain
the vector field at a point within \(O(v(fy))\) of \(fy\).
The mixed derivative has a factor \(v(y)\). These estimates give a
uniform \(C^2\) bound after division.

The component along \(V_{fy}/v(fy)\) has time derivative one at the
origin. Solving for its zero by the uniform implicit function theorem
gives \eqref{eq:scaled}. Differentiation at zero gives
\begin{equation}\label{eq:quotient}
      D_0p_y=\frac{v(y)}{v(fy)}
      \operatorname{proj}_{N_{fy}}D_y f|_{N_y}.
\end{equation}
The projected map represents the induced map on the quotient by the
flow line. Its inverse is represented by the corresponding projection
of \(Df^{-1}\). This proves the remaining bound.
\end{proof}

\paragraph{The two exponents.}
Ruelle's inequality for \(f\) and \(f^{-1}\) gives at least one
positive and one negative exponent, since
\(h_\mu(f^{-1})=h_\mu(f)>0\). In the flow case the equilibrium set
has measure zero by ergodicity. The invariant flow line has exponent
zero. Indeed, at a recurrent regular point where exponents exist,
\[
             \frac{\|D_y f^n V_y\|}{\|V_y\|}
                        =\frac{v(f^ny)}{v(y)}
\]
tends to one along a recurrent subsequence. This argument uses only
invariance and ergodicity for the time-one map. By the multiplicative
ergodic theorem the quotient has the two remaining exponents.
Equivalently the stable and unstable lines project with the same
exponents, since the angles of the Oseledets splitting are tempered.
The scalar in \eqref{eq:quotient} telescopes to \(v(y)/v(f^ny)\),
of exponential rate zero. Thus in both settings the two-dimensional
cocycle \(A_y=D_0p_y\) has exponents
\(\lambda_s<0<\lambda_u\). We use the standard entropy and
multiplicative ergodic theorems in the forms of~\cite{KH}.

\paragraph{Lyapunov coordinates.}
Fix \(0<\xi<\min(-\lambda_s,\lambda_u)\) and write \(\lambda=e^{-\xi}\).
There are measurable linear isomorphisms \(C_y\) from \(\R^2\) to the
chart planes, of norm at most one, with
\begin{equation}\label{eq:diagonal}
 C_{fy}^{-1} A_y C_y=\operatorname{diag}(a_y,b_y),\qquad
             |a_y|,\ |b_y|^{-1}\le\lambda .
\end{equation}
For every \(\eps>0\), almost everywhere
\begin{equation}\label{eq:tempered}
             L(y)=\sup_{j\in\Z}e^{-\eps |j|}
                             \|C_{f^jy}^{-1}\|<\infty .
\end{equation}
Here and below the pair \((s,u)\) has the maximum norm.

For details, choose measurable unit vectors \(e_s,e_u\) on the two
lines. Divide them by twice the respective lengths
\[
 \left(\sum_{k\ge0} e^{2\xi k}\|A_y^{(k)}e_s\|^2\right)^{1/2},
 \qquad
 \left(\sum_{k\ge0} e^{2\xi k}\|A_y^{(-k)}e_u\|^2\right)^{1/2},
\]
where \(A_y^{(k)}\) denotes the cocycle iterate. Take these vectors
as columns. Shifting the sums proves \eqref{eq:diagonal}.
On either line the logarithm of expansion to time \(j\) equals
\(\lambda_i j+E_j\) with \(|E_j|\le C_\nu(y)+\nu |j|\) for any
\(\nu>0\). Expansion from \(j\) to \(j\pm k\) is obtained by
subtraction. Its error is at most \(2C_\nu(y)+2\nu|j|+\nu k\).
For small \(\nu\) the sums at \(f^j y\) are therefore bounded after
taking square roots by a constant times \(e^{2\nu|j|}\).
The sine of the angle changes by the absolute determinant divided by
the two line expansions, a ratio of exponential rate zero in both
time directions. These estimates give \eqref{eq:tempered}.

\subsection{A boundary value problem on an orbit segment}\label{sec:mixed}

Use \(\alpha=1\) for the flow. Choose \(\kappa>0\) with
\(\lambda e^\kappa<1\), and then \(0<\eps<\alpha\kappa\).
Take a compact set \(B_0\) of positive measure on which \(L\le L_0\)
and \(C_y\) varies continuously in a local frame. For flows require
\(v\ge v_0>0\) on \(B_0\). These choices follow from
\eqref{eq:tempered}, inner regularity and Lusin's theorem.
Take \(B_0\) in the invariant full-measure set where the preceding
estimates hold.

For the rest of this subsection consider any reference segment
\[
         y_j=f^jy,\quad 0\le j\le n,\qquad y_0,y_n\in B_0 .
\]
Only the two ends are required to lie in \(B_0\). In particular the
interior of a flow segment may pass arbitrarily close to equilibria.
Write \(m_j=\min(j,n-j)\). Applying \eqref{eq:tempered} forward
from \(y_0\) and backward from \(y_n\) gives
\begin{equation}\label{eq:bothends}
 \|C_{y_j}^{-1}\|\le
     \min\{L_0e^{\eps j},L_0e^{\eps(n-j)}\}
      = L_0 e^{\eps m_j}.
\end{equation}

\paragraph{Uniform control of the nonlinear terms.}
In the chart \(\Psi_z(w)=E_z(C_z w)\), a local step has the form
\begin{equation}\label{eq:step}
 C_{y_{j+1}}^{-1}p_{y_j}(C_{y_j} w)
       =(a_j s,b_j u)+R_j(w),\qquad w=(s,u),
\end{equation}
where \(a_j=a_{y_j}\), \(b_j=b_{y_j}\) and \(R_j(0)=D R_j(0)=0\).
We restrict the radius at step \(j\) to \(\rho e^{-\kappa m_j}\).
This compensates for the possible growth in \eqref{eq:bothends}.
Indeed the uniform H\"older bound \(H\) on \(Dp_z\), together with
\(\|C_z\|\le1\), gives
\begin{equation}\label{eq:nonlinear}
 \sup_{|w|\le\rho e^{-\kappa m_j}}\|DR_j(w)\|
 \le H L_0 e^{\eps m_{j+1}}\rho^\alpha e^{-\alpha\kappa m_j}
 \le H_0\rho^\alpha,\qquad H_0=H L_0 e^\eps .
\end{equation}
We used \(m_{j+1}\le m_j+1\) and \(\eps<\alpha\kappa\).
The constants are independent of \(n\) and of the segment.

Fix \(q\) strictly between \(\lambda e^\kappa\) and one.
Choose \(\rho_0>0\) within the uniform chart domains so that
\[
     e^\kappa(\lambda+H_0\rho_0^\alpha)\le q .
\]
For flows also ensure that all the times in \eqref{eq:scaled}
on this domain lie between \(1/2\) and \(3/2\). We can decrease
\(\rho\le\rho_0\) later without changing \(q\).

\begin{lemma}[Prescribing opposite ends]\label{lem:mixed}
For \(0<\rho\le\rho_0\) and any \(|s_0|,|u_n|\le\rho\) there is a
unique solution of \eqref{eq:step} with these boundary coordinates
and
\begin{equation}\label{eq:decay}
               |w_j|\le\rho e^{-\kappa m_j}\qquad(0\le j\le n).
\end{equation}
In the norm \(\|w\|_*=\max_j e^{\kappa m_j}|w_j|\) the solution
depends on \((s_0,u_n)\) with Lipschitz constant at most
\(L_*=(1-q)^{-1}\). There is a constant \(C_{\rm end}\), independent
of the segment, its length and \(\rho\), such that
\begin{equation}\label{eq:endpoints}
     \max(|u_0|,|s_n|)\le \lambda^n\rho+C_{\rm end}\rho^{1+\alpha}.
\end{equation}
\end{lemma}
\begin{proof}
Propagate the stable coordinate forward and the unstable coordinate
backward. On the ball \(\|w\|_*\le\rho\), set the two prescribed
outputs to their boundary values and update the others by
\begin{equation}\label{eq:update}
 s_{j+1}'=a_j s_j+R_j^s(w_j),\qquad
 u_j'=b_j^{-1}\big(u_{j+1}-R_j^u(w_j)\big),\quad 0\le j<n .
\end{equation}
Fixed points solve the original forward equations in both
coordinates. Neighboring weights differ by at most \(e^\kappa\).
Consequently the stable update has Lipschitz constant at most
\(e^\kappa(\lambda+H_0\rho^\alpha)\), and the unstable one at most
\(\lambda(e^\kappa+H_0\rho^\alpha)\). Both are at most \(q\).
The free outputs vanish at the zero sequence, and the prescribed
outputs have weight one. Thus the update maps the ball to itself
and is a contraction. Changing the prescribed pair by distance \(d\)
changes the update at a given sequence by at most \(d\), and the
fixed point by at most \(L_*d\).

For the linear problem \(R_j=0\), propagation in the two contracting
directions gives \(|u_0|,|s_n|\le\lambda^n\rho\).
By \eqref{eq:nonlinear}, restoring the remainders changes the update
by at most \(e^\kappa H_0\rho^{1+\alpha}\) in the weighted norm.
Thus \(C_{\rm end}=L_* e^\kappa H_0\) works.
\end{proof}

\subsection{From a local solution to an actual orbit}\label{sec:elapsed}

For a solution in Lemma~\ref{lem:mixed} let
\[
                       X_j=\Psi_{y_j}(w_j).
\]
These are points of the manifold. The uniform chart bounds, including
the upper speed bound for flows, give a constant \(C_E\) with
\begin{equation}\label{eq:local-distance}
          \dist(X_j,y_j)\le C_E\rho e^{-\kappa m_j}.
\end{equation}
On a surface \eqref{eq:step} says precisely \(X_{j+1}=f(X_j)\).
For flows \(X_{j+1}\) generally differs from \(f(X_j)\). The local
map follows the flow to the next prescribed section near time one.
To compare
the two orbits at equal times we need to keep track of the elapsed
time along the entire sequence.

\paragraph{Times in the moving sections.}
Write \(C_\theta\) for the bound in Lemma~\ref{lem:speed}, so that
\(|\theta_z(v)|\le C_\theta |v|\). Define
\[
 \theta_j=\theta_{y_j}(C_{y_j}w_j),\qquad
 \sigma_j=\sum_{i=0}^{j-1}\theta_i,\qquad \sigma_0=0.
\]
By \eqref{eq:step} the output of \(p_{y_j}\) is exactly
\(C_{y_{j+1}}w_{j+1}\). Substituting in \eqref{eq:scaled} and
composing the identities gives
\begin{equation}\label{eq:elapsed}
        X_{j+1}=\phi^{1+\theta_j}X_j,\qquad
        X_j=\phi^{j+\sigma_j}X_0 .
\end{equation}
Thus all points lie on a single orbit, in time order. For every
partial sum we have
\begin{equation}\label{eq:sum}
 |\sigma_j|\le \sum_{i=0}^{n-1}|\theta_i|
   \le C_\theta\rho\sum_{i=0}^{n-1} e^{-\kappa m_i}
   \le A\rho,\qquad A=\frac{2C_\theta}{1-e^{-\kappa}} .
\end{equation}
There are at most two indices at each distance from the nearer end.
This is why the estimate costs \(O(\rho)\) over a segment of
arbitrary length.

\paragraph{Times on a fixed section.}
Later we will move \(X_0,X_n\) onto one common section by short
signed flow times \(h_0,h_n\) with \(|h_0|,|h_n|\le\rho\).
Denote the projected points by \(x=\phi^{h_0}X_0\) and
\(x'=\phi^{h_n}X_n\). The starting projection is subtracted from
elapsed time and the terminal one is added. In particular
\begin{equation}\label{eq:projected-times}
 \begin{aligned}
   X_j &= \phi^{j+\sigma_j-h_0}x,\\
   x'  &= \phi^T x,\qquad T=n+\sigma_n+h_n-h_0,\qquad
                              |T-n|\le(A+2)\rho .
 \end{aligned}
\end{equation}
See Figure~\ref{fig:times} for the two ways to reach \(X_j\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,inner sep=3pt]
 \node[ink] (L) at (0,0) {\(x\)};
 \node (A) at (2,0) {\(X_0\)};
 \node (B) at (5.55,0) {\(X_j\)};
 \node (C) at (10,0) {\(X_n\)};
 \node[ink] (R) at (12,0) {\(x'\)};
 \node[rust] (D) at (5.55,-1.6) {\(f^jx\)};
 \draw[->,ink] (L) -- node[above] {\(-h_0\)} (A);
 \draw[->] (A) -- node[above] {\(j+\sigma_j\)} (B);
 \draw[->] (B) -- node[above] {\(n-j+\sigma_n-\sigma_j\)} (C);
 \draw[->,ink] (C) -- node[above] {\(h_n\)} (R);
 \draw[->,rust] (L) |- node[pos=.72,above] {\(j\)} (D);
 \draw[->,rust] (D) -- node[right] {\(\sigma_j-h_0\)} (B);
\end{tikzpicture}
\caption{Each arrow is flow for the indicated signed time.
The top row goes from the common section back to itself.
The lower path compares the actual integer-time point with the
hit in the moving section at \(y_j\).}\label{fig:times}
\end{figure}

At the integer time \(j\), \(\phi^j x=\phi^{h_0-\sigma_j}X_j\).
The speed bound \(V_{\max}=\sup\|V\|\) and \eqref{eq:local-distance}
therefore give
\begin{equation}\label{eq:shadow}
 \dist(f^jx,y_j)\le V_{\max}(|h_0|+|\sigma_j|)
      +C_E\rho e^{-\kappa m_j}\le C_*\rho,\qquad
 C_*=C_E+V_{\max}(1+A).
\end{equation}
The window test uses only the bound on \(T\). Disjointness of the
strips will use \eqref{eq:shadow} at \emph{every} intermediate
integer. Both constants have been fixed before selecting the common
section. For a surface set \(x=X_0\), \(x'=X_n\), \(C_*=C_E\)
and omit all time adjustments.

\subsection{One section for all returning segments}\label{sec:common}

We now choose the constants for Proposition~\ref{prop:crossings}.
The order matters. If the set of allowed endpoints shrank with \(n\),
the recurrence estimate at the end of the proof could lose its
positive lower bound.

\paragraph{Fix the separation scale.}
Write \(h=h_\mu(f)\). The measure is nonatomic by ergodicity and
positive entropy. Its entropy is finite by Ruelle's inequality and
the derivative bound on its compact support. The Brin--Katok local
entropy formula~\cite{BK} gives, for \(\mu\)-almost every \(y\),
\[
 \lim_{\zeta\downarrow0}\liminf_{n\to\infty}
      -\frac{1}{n}\log\mu(B_n^f(y,2\zeta))=h .
\]
Fix \(0<\eta<h\). Choose \(\zeta>0\) small and then \(n_0\)
large so that on a compact set \(B_1\subset B_0\) of positive
measure,
\begin{equation}\label{eq:ballmass}
 \mu(B_n^f(y,2\zeta))\le e^{-n(h-\eta)}\qquad(n\ge n_0).
\end{equation}
Indeed, first take a radius at which the lower limit exceeds
\(h-\eta/2\) on a set of positive measure in \(B_0\). On this set
the estimate holds eventually. One common starting time works
on a positive-measure subset, from which we take a compact part.

\paragraph{Fix the plane and the time window.}
Choose \(y_*\in\supp(\mu|_{B_1})\), so every neighborhood of \(y_*\)
meets \(B_1\) in positive measure. In a background chart centered
there, take the affine plane parametrized by \(\Gamma\) with
\(\Gamma(0)=y_*\) and \(D_0\Gamma=D_0\Psi_{y_*}\).
For a surface this gives a coordinate chart. For a flow its image
is transverse, and we use \(V_{y_*}\) as the third coordinate vector.
Choose a square \(D^+\) about zero in the plane. In the flow case
take it small enough that the normal derivative is positive on a
box containing \(\Gamma(D^+)\) in its interior. By compactness and
continuity there is a rational \(\Delta>0\) for which trajectories
from \(\Gamma(D^+)\) stay in the box up to time \(\Delta\).
This is precisely the separation test of Section~\ref{sec:search}.
Choose any rational \(0<\delta<\Delta/2\).
The same \(\Delta\) will work however small we make the inner square.

\paragraph{Project nearby endpoint charts.}
For \(z\in B_1\) near \(y_*\) define \(\Theta_z\) and the short
signed time \(e_z\) by
\begin{equation}\label{eq:projection}
                 \Gamma(\Theta_z(w))=\phi^{e_z(w)}\Psi_z(w).
\end{equation}
For the surface take \(\Theta_z=\Gamma^{-1}\Psi_z\) and \(e_z=0\).
For flows the local flow box gives a unique such pair near the
origin. Its dependence on \(z\) is continuous in the \(C^1\) topology
on a common small square, since the frame \(C_z\) varies continuously
on \(B_1\). The choice of tangent vectors gives
\[
 \Theta_{y_*}(0)=0,\qquad D_0\Theta_{y_*}=\id,\qquad
 e_{y_*}(0)=0,\qquad D_0e_{y_*}=0.
\]
For the last two derivative assertions, differentiate
\eqref{eq:projection} at \(y_*,0\) and separate the plane and flow
components.

\paragraph{Choose the radius before the endpoint set.}
Take \(0<\gamma<1/32\) with \(\gamma L_*<1/2\).
Choose \(0<\rho\le\rho_0\) so small that \(D=[-\rho/2,\rho/2]^2\)
lies inside \(D^+\) and
\begin{equation}\label{eq:radius}
       C_{\rm end}\rho^\alpha<1/32,\qquad
       2C_*\rho<\zeta,\qquad
       (A+2)\rho<\delta\quad\text{for flows}.
\end{equation}
Decrease \(\rho\) further so that on \(|w|\le\rho\),
\(\|D_w\Theta_{y_*}-\id\|<\gamma/2\) and
\(\|D_we_{y_*}\|<1/2\). Integrating from the origin gives
\(|\Theta_{y_*}(w)-w|\le\gamma\rho/2\) and \(|e_{y_*}(w)|\le\rho/2\).
Now fix \(\rho\). By continuity choose a neighborhood \(U\) of
\(y_*\) such that for \(z\in B=B_1\cap U\) we have
\begin{equation}\label{eq:coordchange}
 \|\Theta_z-\id\|_\infty\le\gamma\rho,\qquad
 \|D\Theta_z-\id\|_\infty\le\gamma,\qquad
 \|e_z\|_\infty\le\rho .
\end{equation}
In particular \(\Theta_z\) is injective on the square, and
\(\mu(B)>0\). The derivative bound controls the distortion, while
the first bound also controls translation of the center.

Finally choose \(n_1\ge n_0\) with \(\lambda^{n_1}<1/32\)
and, for flows, \(n_1>\delta\). From here on the entire construction
uses this one set \(B\), square \(D\) and, for flows, window half-width
\(\delta\), for all \(n\ge n_1\).

\subsection{One strip per segment and the entropy count}\label{sec:count}

\begin{proof}[Proof of Proposition~\ref{prop:crossings}]
Fix \(n\ge n_1\) and \(y\in B\cap f^{-n}B\). We first construct
a single strip. All coordinates in \(D\) will be common coordinates,
with the stable coordinate vertical.

\paragraph{Specifying endpoints in the common plane.}
In Lemma~\ref{lem:mixed} we prescribed the pair \(p=(s_0,u_n)\)
in the \emph{moving} charts. The desired prescription is now
\(t=(\widetilde s_0,\widetilde u_n)\) in the \emph{common} chart.
For the solution \(w_j(p)\), put
\(\widetilde w_i(p)=\Theta_{y_i}(w_i(p))\) for \(i=0,n\).
Let \(\pi_s,\pi_u\) denote the two coordinate projections. The
map from the old prescription to the new one is
\[
 \begin{aligned}
     p &\longmapsto p+E(p),\\
  E(p)&=\big(\pi_s(\Theta_{y_0}-\id)(w_0(p)),
               \pi_u(\Theta_{y_n}-\id)(w_n(p))\big).
 \end{aligned}
\]
The endpoint weights in \(\|\cdot\|_*\) are one. Thus the two
endpoint maps have Lipschitz constants at most \(L_*\), regardless
of \(n\). By \eqref{eq:coordchange} and the maximum norm,
\(\|E\|_\infty\le\gamma\rho\) and \(\operatorname{Lip}(E)\le\gamma L_*<1/2\).
For any \(t\in D\), the map \(p\mapsto t-E(p)\) takes
\([-\rho,\rho]^2\) into itself and is a contraction. Its fixed
point specifies the desired solution uniquely and continuously
in \(t\).

Writing \(t=(s,u)\), we can now express the two projected endpoints
as
\begin{equation}\label{eq:unused}
 \widetilde w_0=(s,U_y(s,u)),\qquad
 \widetilde w_n=(S_y(s,u),u),\qquad
             |U_y(s,u)|,\ |S_y(s,u)|<\rho/8 .
\end{equation}
Indeed each unused coordinate is bounded by
\(\rho(\lambda^n+C_{\rm end}\rho^\alpha+\gamma)<3\rho/32\)
by \eqref{eq:endpoints}, \eqref{eq:radius} and \eqref{eq:coordchange}.

\paragraph{Identifying the return map.}
Set \(x=\Gamma(\widetilde w_0)\), \(x'=\Gamma(\widetilde w_n)\).
For surfaces \(x'=f^n x\). For flows use
\(h_i=e_{y_i}(w_i)\), \(i=0,n\), in \eqref{eq:projected-times}.
The hit at \(x'\) occurs strictly within \([n-\delta,n+\delta]\)
by \eqref{eq:radius}, and \(x'\in\Gamma(D)\). Since the window
has length less than \(\Delta\), this hit is the unique one on
\(\Gamma(D^+)\) in the window. In both cases, then, the map \(P\)
tested in Section~\ref{sec:cert} satisfies
\begin{equation}\label{eq:strip-map}
                     P(s,U_y(s,u))=(S_y(s,u),u).
\end{equation}

\paragraph{Why the initial points fill a strip.}
For each fixed \(s\), \(u\mapsto U_y(s,u)\) is injective by
\eqref{eq:strip-map}, since its value together with \(s\) determines
the return point and hence \(u\). It is continuous, so its image
is the entire interval between \(U_y(s,-\rho/2)\) and
\(U_y(s,\rho/2)\). These two values never agree, and their order
is constant as \(s\) varies. Their graphs bound a closed vertical
strip spanning \(D\). By \eqref{eq:unused} the strip lies strictly
inside \(|u|<\rho/4\), its sides map to opposite lines \(u=\pm\rho/2\),
and the image stays in \(|s|<\rho/8\). These are the strict tests
\eqref{eq:cross} with \(a=\rho/2\) and \(b=\rho/4\).

\paragraph{Counting disjoint strips.}
Every initial point in the strip satisfies
\(\dist(f^j x,f^j y)\le C_*\rho\) for \(0\le j<n\) by
\eqref{eq:shadow}. Hence if the strips for \(y\) and \(z\) meet,
then \(d_n^f(y,z)\le2C_*\rho<\zeta\). The comparison is at the
same integer times, even when the two return times differ.

By the mean ergodic theorem the Ces\`aro average of
\(\mu(B\cap f^{-n}B)\) tends to \(\mu(B)^2\). Thus for arbitrarily
large \(n\ge n_1\) this measure is at least \(c=\mu(B)^2/2>0\).
Take a maximal \((n,\zeta)\)-separated subset \(Y_n\) of the
intersection. It is finite by compactness of the support.
Its strips are pairwise disjoint, and its \(2\zeta\)-Bowen balls
cover the intersection. By \eqref{eq:ballmass},
\[
 c\le \sum_{y\in Y_n}\mu(B_n^f(y,2\zeta))
          \le |Y_n|\,e^{-n(h-\eta)} .
\]
This gives the desired count. For each such \(n\), the strips are
compact and disjoint and all the tests have strict margins. Thus
the rational approximations of Section~\ref{sec:search} preserve
the same count and window. Their required precision may depend on
\(n\), while the estimates producing the count are uniform.
\end{proof}

\section{The low-dimensional algorithms}\label{sec:applications}

\subsection{Closing the entropy bracket}

\begin{proof}[Computability and zero entries in Theorem~\ref{thm:spectra}]
For a surface diffeomorphism or the time-one map of a three-dimensional
flow, enumerate the bound zero and the bounds of Section~\ref{sec:cert}.
For every positive-entropy ergodic measure, Proposition~\ref{prop:crossings}
gives bounds at least
\[
             \frac{n(h_\mu(f)-\eta)+\log c}{n+\delta}
\]
along an unbounded sequence, with \(\delta=0\) for a surface.
By the variational principle and ergodic decomposition the supremum
is \(\h(f)\). Enumerating rationals strictly below these bounds gives
the lower cut. In the surface case this uses just a continuous name
under the \(C^{1+\alpha}\) promise.

Theorem~\ref{thm:upper} gives the upper cut, using the computed
time-one map in the flow case. To achieve a requested error, run both
enumerations until a rational bracket shorter than the error appears.
Equality of their limiting values ensures termination, also at zero.

In dimension at most one, positive entropy for a diffeomorphism is
excluded by the two Ruelle inequalities. For a flow in dimension at
most two, a positive-entropy ergodic measure would also have the zero
exponent along the flow line, as shown in Section~\ref{sec:segments}.
This would require at least three dimensions.
\end{proof}

\subsection{The H\'enon family including zero Jacobian}\label{sec:henonproof}

Write the factors as \(H_i(x,y)=(y,p_i(y)-a_i x)\) in order of
application. Neither search requires a decision as to which, if
any, of the \(a_i\) vanish.

\begin{proof}[Proof of Theorem~\ref{thm:henon}]
\emph{A common compact enclosure.}
Compute a rational \(R>0\) so large that for every factor
\[
          |p_i(t)|>2(1+|a_i|)|t|\qquad (|t|>R).
\]
Use a strictly positive lower bound on the absolute leading coefficient
and upper bounds on the remaining coefficients. Insert the intermediate
factor images into a bounded full \(H\)-orbit. The resulting sequence
of pairs \((x_{j-1},x_j)\) is bounded since each of the finitely many
partial compositions maps bounded sets to bounded sets. At step \(j\)
we have \(x_{j+1}=p_i(x_j)-a_i x_{j-1}\) for the appropriate \(i\).
If \(M=\sup_{j\in\Z}|x_j|>R\), take
\(|x_j|>\max(R,M/2)\). Then
\[
 (1+|a_i|)M < |p_i(x_j)|\le |x_{j+1}|+|a_i||x_{j-1}|
                                      \le(1+|a_i|)M ,
\]
a contradiction. Thus \(X=[-R,R]^2\) contains every such orbit.

\emph{Upper bounds from finite segments.}
Let \(K_m\) be the set of central coordinates \(z_0\) of segments
\[
       (z_{-m},\ldots,z_m)\in X^{2m+1},\qquad
       z_{j+1}=H(z_j)\quad(-m\le j<m).
\]
These are nested compact sets and \(K_H=\bigcap_m K_m\), by a
diagonal subsequence argument. To test \(K_m\subset U\) for an
effectively open \(U\), test whether the entire product box is covered
by the condition \(z_0\in U\) together with the open conditions
\(z_{j+1}\ne H(z_j)\). If \(K_H\subset U\), some \(K_m\subset U\).
In particular, testing complements of closed rational balls in \(X\)
gives a negative name of \(K_H\). Since \(H(K_H)=K_H\),
Theorem~\ref{thm:upper} applies.

If \(L\) is compact and \(H(L)\subset L\), every invariant probability
on \(L\) has support \(S\) with \(H(S)=S\), by continuity, compactness
and invariance. Each point of \(S\) therefore has a full orbit in
\(S\), so \(S\subset K_H\). The variational principle proves the
asserted equality with the supremum over \(L\).
When \(H\) is invertible, it extends to the one-point compactification
by fixing infinity. Almost every finite point for an invariant
probability there is recurrent in both directions. The enclosure
argument also excludes unbounded recurrent excursions in this case.
Indeed outside \(X\), if \(|y|\ge|x|\), each forward factor preserves
this inequality and more than doubles the maximum norm. If
\(|x|>|y|\), the inverse factor
\(((p_i(x)-y)/a_i,x)\) does the same backwards. Thus only \(K_H\)
and the fixed point at infinity can carry invariant probabilities.

\emph{One search for lower bounds.}
Enumerate the crossing tests of Section~\ref{sec:search} on the
plane for all cyclic permutations of the factors. These maps have
the same entropy on bounded full orbits. In fact for \(H=B\circ A\)
and \(H'=A\circ B\), applying \(A\) to full orbits gives a
semiconjugacy \(K_H\to K_{H'}\). It is onto, since for any full
\(H'\)-orbit \((z_j)\) in a bounded set the points \(B(z_{j-1})\)
form a bounded full \(H\)-orbit lifting it. The reverse factor
is given by \(B\). Thus every certificate is sound by
\eqref{eq:mapbound} and the compact-set characterization just proved.

If all \(a_i\ne0\), Proposition~\ref{prop:crossings} applied to
ergodic measures on \(K_H\) proves completeness. Suppose instead
that some \(a_i=0\). Start the composition at such a factor and
denote this cyclic permutation by \(G\). Then
\[
        G(x,y)=P(y),\qquad P(y)=(A_0(y),g(y)),\qquad
                    G^k(x,y)=P(g^{k-1}(y)).
\]
Here \(g\) is a polynomial of degree at least two. At each step
the degree of the second component is strictly larger than that
of the first, and composition with the next polynomial multiplies
that degree. Writing \(Y=\operatorname{pr}_2 K_G\), we have
\(g(Y)=Y\) and \(P(Y)=K_G\). The projection and \(P\) give factors
in opposite directions, so \(\h(G|_{K_G})=\h(g|_Y)\).

\emph{Lifting interval crossings.}
Take a closed interval \(J=[-L,L]\) containing \(Y\) in its interior,
with \(|g(\pm L)|>L\). Clip \(g\) to \(J\) by composing with
nearest-point projection to obtain \(g_J:J\to J\).
Its entropy is at least \(\h(g|_Y)\).
By Misiurewicz's interval horseshoe theorem
\cite[Definition~3.13 and Theorem~8]{BuzziInterval}, if this last
entropy is positive we can find disjoint compact intervals
\(J_1,\ldots,J_N\) such that each \(g_J^k(J_i)\) covers their union
and \((\log N)/k\) approaches \(\h(g_J)\) from below.

We can arrange strict crossings inside \(\operatorname{int} J\).
For each word \(i_1\cdots i_b\), start with \(J_{i_b}\) and work
backwards. Inside \(J_{i_j}\) choose a compact subinterval mapped
by \(g_J^k\) onto the interval just chosen, using the intermediate
value theorem. The \(N^b\) initial intervals are disjoint because
different words visit disjoint intervals at their first difference.
Each maps under \(g_J^{bk}\) onto \(g_J^k(J_{i_b})\), which contains
the hull of the original intervals. Discard the leftmost and
rightmost initial intervals. The hull of those remaining lies
strictly inside that original hull, and the rate
\(\log(N^b-2)/(bk)\) tends to \((\log N)/k\).

Relabel these intervals and the iterate as \(J_i\) and \(k\).
Choose two values in \(\operatorname{int} J\), one strictly to
each side of their common hull and in every \(g_J^k(J_i)\).
In each \(J_i\) choose preimages of these two values. Any clipping
would put an iterate in \(\partial J\), which is forward invariant
under \(g_J\), contradicting the interior final value. The selected
endpoints therefore give the same strict crossing for \(g^k\).

Take \(y\) horizontal and \(x\) vertical in a rectangle whose
horizontal range contains the chosen intervals in its interior.
Use the subintervals between the selected endpoints as strip bases.
Choose the vertical half-height strictly larger than the maximum
of \(|A_0(g^{k-1}(y))|\) on these bases. Then \(G^k\) satisfies
\eqref{eq:cross}, after affine rescaling, with a larger chart
containing all the images. The strict margins give rational
certificates by Section~\ref{sec:search}. This proves completeness
also at zero Jacobian. Both cases justify the same enumeration,
so no test for equality of a coefficient to zero is needed.
\end{proof}

\section{Realizing entropy by selecting invariant fibers}\label{sec:realization}

We first produce a continuous range of entropy values in dimension
two. A third coordinate will allow us to keep precisely the part of
that range below a prescribed upper bound.

\subsection{A disk isotopy}

\begin{lemma}\label{lem:disk}
There is a jointly computably smooth isotopy \(\Psi_v\), \(0\le v\le1\),
of the plane, supported in a common compact subset of a disk, with
\(\Psi_0=\id\) and \(\h(\Psi_1)\ge\log 2\). Here entropy is taken on
the disk, or equivalently after extension by the identity to a closed
surface. The function
\[
                   H_k(v)=\h((\Psi_v)^k)
\]
is computable and continuous, uniformly in \(k\ge1\), and its range
contains \([0,k\log 2]\).
\end{lemma}
\begin{proof}
In horizontal and vertical coordinates \((x,y)\), take two strips
centered at \((\pm5/8,0)\) of half-width \(1/8\) and half-height one.
For \(\sigma=\pm1\) prescribe on the corresponding strip the map
\[
           (x,y)\longmapsto
        \big(16(x-\sigma\,5/8),\,y/8+\sigma/2\big).
\]
The two horizontal images are disjoint and their ends at \(x=\pm2\)
give strict crossings in the unit square \([-1,1]^2\).

To realize the prescriptions, use affine motions \(i_v^\sigma\)
of slightly enlarged strips. Shrink about the two centers by a common
small rational factor, translate the centers along straight segments
to \((0,\sigma/2)\), change the small linear parts by interpolating
from the identity matrix to \(\operatorname{diag}(16,1/8)\) times
the same small factor, and expand to the final size.
The translating centers have a positive minimum separation since
their difference is \((5(1-t)/4,t)\) at stage time \(t\).
The final expansions stay inside disjoint enlarged image rectangles.
Thus suitable rational enlargements and a shrink factor can be found
by strict compact tests. Parametrize the stages by smooth computable
steps constant near the ends.

For each reference strip choose a smooth computable cutoff
\(\omega_\sigma\) equal to one there and supported in its enlargement.
Integrate the field
\[
 U(v,x)=\sum_{\sigma=\pm1}
   \omega_\sigma\big((i_v^\sigma)^{-1}x\big)
   (\partial_v i_v^\sigma)\big((i_v^\sigma)^{-1}x\big),
       \qquad x\in\R^2 .
\]
The summands have disjoint supports at each time, so uniqueness
of solutions makes each strip follow its prescribed motion.
All supports are in a fixed disk. The flow from time zero gives
\(\Psi_v\), and \eqref{eq:mapbound} gives the terminal entropy bound.
By rescaling, the support fits in any specified open disk.
Apply Section~\ref{sec:applications} on a fixed closed surface to
compute \(H_k\) from \(v\). Extending by the identity adds only fixed
points. Computability implies continuity, and the intermediate value
theorem gives the range.
\end{proof}

The positive terminal entropy also shows why the input representation
matters. Conjugating \(\Psi_1\) into disks of radius tending to zero
gives smooth diffeomorphisms converging uniformly to the identity,
all with entropy at least \(\log 2\). A uniform two-sided algorithm
from continuous names alone would imply continuity in this topology.

\begin{corollary}\label{cor:surface}
Every \(r\in\Comp\) occurs on a closed surface by a computably smooth
diffeomorphism isotopic to the identity in a coordinate disk.
\end{corollary}
\begin{proof}
For zero take the identity. For \(r>0\) choose \(k\log 2>r\).
The computable function \(H_k-r\) has opposite strict signs at the
endpoints. If its zero set contains an interval of positive length,
a rational zero exists. Otherwise, in the middle third of each
opposite-sign bracket, search in parallel for a rational point with
certified nonzero sign. Such points exist by continuity and empty
interior of the zero set. Keep the subinterval whose endpoints have
opposite signs. The lengths shrink by a factor at most \(2/3\),
so the limiting zero \(v\) is computable. Use \((\Psi_v)^k\), with
isotopy \((\Psi_{\lambda v})^k\), \(0\le\lambda\le1\).
This is an existence argument for a computable parameter for each
\(r\). The uniform construction in the next dimension will avoid
choosing a zero.
\end{proof}

\subsection{A smooth function from an open set}

\begin{lemma}\label{lem:zero}
From an enumeration of a relatively open set \(U\) in a compact
rational box one can compute a smooth name of a nonnegative function
\(\beta\) with \(\{\beta>0\}=U\) on the box. The construction allows
circle coordinates and parameters. In coordinates where \(U\) avoids
a specified boundary collar the function can be supported away from
the boundary.
\end{lemma}
\begin{proof}
Represent \(U\) by an ambient open set, using periodic charts for a
circle. Enumerate smaller open boxes with closures in that set and
interiors covering it. In support-restricted coordinates intersect
the ambient set first with the corresponding interior region.
On each smaller box take a bump positive throughout the interior
and zero outside, using products of translates and reflections of
\[
                    E(x)=
           \begin{cases}e^{-1/x}&x>0,\\0&x\le0.\end{cases}
\]
All derivatives are computable, since for \(x>0\) they are polynomials
in \(1/x\) times \(e^{-1/x}\), with effective decay at zero.
The same function gives the smooth steps used above via
\(E(x)/(E(x)+E(1-x))\).

Schedule at most one bump per stage, padding with zeros at empty
stages. At stage \(i\ge1\) multiply the bump by a positive rational
so that all derivative norms of orders \(0,\ldots,i\) are bounded by
\(2^{-i}\), using computable bounds for the finitely many derivatives.
The sum is smooth, and its tail past stage \(k\) is bounded by \(2^{-k}\)
in each order at most \(k\). Nonnegativity proves the positivity
claim. Padding makes the construction uniform even for the empty set.
\end{proof}

\subsection{The extra coordinate}

\begin{proof}[Proof of Theorem~\ref{thm:profiles} for diffeomorphisms]
For necessity, Theorem~\ref{thm:upper} works with the parameter as
an oracle. A successful strict upper test is an effectively open
condition on the parameter. Explicitly, simulate the test on finite
Cauchy approximations with strict error bounds. For each finite
successful transcript enumerate the rational boxes on which those
approximations are valid. Such transcripts cover the strict sublevel
set since every parameter has a name with strict error bounds.
A finite-valued upper semicontinuous function on a compact cube is
bounded above.

For sufficiency let \(u:P\to[0,\infty)\) have an upper name.
Find a rational \(R>\sup u\) by searching for a sublevel enumeration
covering \(P\), and choose \(k\log 2>R\).
Use coordinates \((s,x,z)\) in an embedded product
\[
             \I\times D^2\times\I^{d-3}
\]
inside the prescribed ball. The \(z\) coordinate is absent when \(d=3\).
Put the isotopy of Lemma~\ref{lem:disk} in an inner disk
\(D_0\Subset D^2\). Choose a smooth computable cutoff
\(0\le\chi\le1\) equal to one on \(D_0\) and zero near \(\partial D^2\).
Let \(\kappa(s)\) and \(\omega(z)\) be smooth computable functions
with values in \(\I\), vanishing on boundary collars and attaining
one, with \(\omega=1\) if \(d=3\). Write
\[
 f_{s,z}=(\Psi_{\kappa(s)\omega(z)})^k,\qquad
                  H(s,z)=H_k(\kappa(s)\omega(z)).
\]
On any slice \(\omega(z)=1\) the range of \(H\) contains \([0,R]\).

Here the effective information about a surface map is decisive.
We can enumerate the open set
\begin{equation}\label{eq:delete}
 U=\{(s,z,t):H(s,z)>u(t)\}
    =\bigcup_{q\in\Q}\{H>q\}\times\{u<q\}.
\end{equation}
It misses the boundary collars in \(s,z\) because \(H=0\) there.
Lemma~\ref{lem:zero} supplies a jointly smooth \(\beta\ge0\)
positive precisely on \(U\).
Let \(\gamma_{z,t}^\tau\) be the time-\(\tau\) map of
\(\dot s=\beta(s,z,t)\). It fixes the zeros of \(\beta\) and moves
each other point strictly to the right at every positive time.
Figure~\ref{fig:drift} illustrates this choice. Define
\begin{equation}\label{eq:drift}
 \begin{aligned}
 B_t(s,x,z)&=(\gamma_{z,t}^{\chi(x)}(s),x,z),\\
 A(s,x,z)&=(s,f_{s,z}(x),z),\qquad F_t=A\circ B_t .
 \end{aligned}
\end{equation}
\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.04cm,y=.85cm,>=Latex,font=\small]
 \draw[black!65,->] (0,0)--(10.55,0) node[right] {\(s\)};
 \draw[black!65,->] (0,0)--(0,3.2);
 \draw[dashed] (0,1.45) node[left] {\(u(t)\)} --(10,1.45);
 \foreach \x in {2,4.6,6.3,8.7}
   {\draw[black!45,densely dotted] (\x,1.45)--(\x,-.4);
    \fill[ink] (\x,1.45) circle (1.8pt);}
 \draw[ink,thick] (0,0)--(.55,0)
   .. controls (1.2,0) and (1.55,.73) .. (2,1.45)
   .. controls (2.45,2.17) and (2.68,2.86) .. (3.3,2.86)
   .. controls (3.92,2.86) and (4.12,2.17) .. (4.6,1.45)
   .. controls (5.13,.655) and (5.77,.655) .. (6.3,1.45)
   .. controls (7,2.5) and (8,2.5) .. (8.7,1.45)
   .. controls (9.1,.85) and (9.13,0) .. (9.58,0)--(10,0);
 \node[ink,above] at (3.3,2.9) {\(H(s,z)\)};
 \foreach \x/\y in {0/2,4.6/6.3,8.7/10}
   {\draw[ink,very thick] (\x,-.4)--(\y,-.4);
    \fill[ink] (\x,-.4) circle (1.8pt) (\y,-.4) circle (1.8pt);}
 \foreach \x/\y in {2.18/4.42,6.48/8.52}
   {\draw[rust,thick,->] (\x,-.4)--(\y,-.4)
    node[midway,below] {\(\beta>0\)};}
 \node[ink,below] at (5.45,-.4) {\(\beta=0\)};
\end{tikzpicture}
\caption{Selection at fixed \(z,t\). Over the solid intervals the disk
fibers are invariant. On the intervening intervals the base moves to
the right wherever the disk dynamics is supported. Every fiber with
\(H(s,z)=u(t)\) survives, regardless of the number of crossings.}\label{fig:drift}
\end{figure}
Both factors are diffeomorphisms, the first inverted by negating
the time and the second by inverting in each disk. Both are the
identity on a common boundary collar and extend by the identity.
Their smooth names are computed by composition and bounded time
integration. Multiplying the time in \(B_t\) and the isotopy
parameter in \(A\) by \(\lambda\in\I\) gives the required isotopy.

Fix \(t\). On the invariant product the coordinate \(s\) never
decreases. For every invariant probability there,
\[
                       \int (s\circ F_t-s)\dd\mu=0,
\]
so \(s\) is invariant almost everywhere. Under an ergodic measure,
\(s\) and \(z\) are therefore constant almost everywhere. If
\(\beta(s,z,t)>0\), the vanishing increment forces \(\chi(x)=0\)
almost everywhere. There the disk map fixes \(x\), so the measure
has zero entropy. If \(\beta(s,z,t)=0\), the entire fiber is invariant
with entropy \(H(s,z)\le u(t)\). Outside the product the map is the
identity. The variational principle gives the upper bound in
\[
                     \h(F_t)=
       \max_{\beta(s,z,t)=0} H(s,z)=u(t).
\]
For the reverse bound take \(z\) with \(\omega(z)=1\). Some \(s\)
satisfies \(H(s,z)=u(t)\). Its fiber is fixed in the base by
\eqref{eq:delete} and realizes the requested entropy.
\end{proof}

\subsection{Autonomous suspension inside a ball}

\begin{proof}[Completion of Theorems~\ref{thm:spectra} and~\ref{thm:profiles}]
The necessary upper restriction for vector fields follows from
Theorem~\ref{thm:upper} applied to their time-one maps.
For the converse let \(J_{\lambda,t}\), \(0\le\lambda\le1\), be a
disk-supported isotopy from the identity to \(F_t\) in dimension
\(d-1\). For \(d\ge4\) use \eqref{eq:drift} inside that disk. For
\(d=3\) use Corollary~\ref{cor:surface} with a single prescribed
computable value. Reparametrize to be constant near the ends.
Its generating field
\[
           W_t(\lambda,x)=(\partial_\lambda J_{\lambda,t})
                                  (J_{\lambda,t}^{-1}x)
\]
is smooth and periodic in \(\lambda\). The inverse has a smooth
name, either by reversing the constituent flows or by compact
injective inversion followed by implicit differentiation.

Embed \(\T\times D^{d-1}\) in the given coordinate ball as a thin
tube around a round circle. This is effective using the radial
normal and the fixed perpendicular axes. Choose an inner disk
containing the common support of the isotopy in its interior.
Let \(\chi\) equal one on this disk and vanish near the outside
boundary, with a smooth computable transition. Set
\begin{equation}\label{eq:suspension}
                 \dot\lambda=\chi(x),\qquad
                 \dot x=W_t(\lambda,x)
\end{equation}
and extend by zero. The tube over the inner disk is invariant.
Its time-one map fixes the circle coordinate and acts at phase
\(\lambda\) by \(J_{\lambda,t} F_t J_{\lambda,t}^{-1}\), by periodicity.
In the remaining collar \(x\) is fixed and the circle motion is a
rotation. Ergodic measures are concentrated on a single phase
in the first region or a single circle in the second. Hence the
entropy is exactly \(\h(F_t)\). The operation is uniform on families.
Together with Corollary~\ref{cor:surface} and the upper and lower
algorithms this proves both theorems.
\end{proof}

\subsection{Parameters and programs}

\begin{corollary}\label{cor:invisible}
In the dimensions of Theorem~\ref{thm:profiles} there is a jointly
computably smooth family on \(\I\) with entropy zero at every
computable parameter and entropy one on a set of measure at least
\(1/2\).
\end{corollary}
\begin{proof}
Run all programs \(e\ge0\) in parallel, each on input \(e+4\).
If it outputs a rational \(q_e\), remove the open interval of
radius \(2^{-e-3}\) about \(q_e\). The union covers every computable
real in \(\I\), since a program approximating that real to precision
\(2^{-n}\) on input \(n\) succeeds at its assigned input. The sum
of the lengths is at most \(1/2\). The remaining set in \(\I\)
is effectively closed, so its indicator is upper-semicomputable.
Apply Theorem~\ref{thm:profiles}.
\end{proof}

\begin{corollary}[Recognizing zero entropy]\label{cor:zero}
In the \(\Right\) entries of Theorem~\ref{thm:spectra}, zero entropy
has a \(\Pi^0_2\) test on promised programs for smooth names and is
\(\Pi^0_2\)-hard even on a uniform sequence of systems supported in
one fixed ball.
\end{corollary}
\begin{proof}
Entropy vanishes precisely when for every \(j\) the upper search
eventually certifies \(\h<2^{-j}\). Conversely, for an enumeration
of the \(e\)-th computably enumerable set \(W_e\), let \(W_{e,i}\)
be the finite set seen through stage \(i\). Uniformly realize the
right-computable value \(\lim_i2^{-|W_{e,i}|}\). It is zero exactly
when \(W_e\) is infinite. This is the standard complete predicate
at level \(\Pi^0_2\). Indeed, for a predicate
\(\forall n\,\exists s\,R(e,n,s)\) with \(R\) decidable, enumerate
\(k\) once witnesses have been found for all \(n<k\).
\end{proof}

\section{Topological and metric entropy with a fixed volume}\label{sec:volume}

For a volume-preserving map a nonnegative increment of a continuous
function must vanish everywhere, by integration and full support.
We replace the drift in \eqref{eq:drift} by a rotation. On a rotating
fiber, forward and backward motion in an auxiliary flow cancel.
On a stationary fiber, motion in that flow can persist at constant
speed. The same closed set then enters two different operations,
a maximum and an integral.

\begin{theorem}\label{thm:volume}
There is a fixed closed computably smooth five-manifold \(M_5\) with a
fixed computably smooth probability volume \(m\) such that, for
jointly computably smooth families of autonomous \(m\)-preserving
flows with time-one maps \(F_t\), each of
\[
                 t\longmapsto\h(F_t),\qquad
                 t\longmapsto h_m(F_t)
\]
separately ranges over all bounded nonnegative upper-semicomputable
functions on \(P\). Both realizations are uniform. For the metric
entropy profile \(u\) one may prescribe the topological entropy
to be any computable constant \(H>\sup_P u\).
In particular each individual spectrum is \(\Right\).
\end{theorem}

\subsection{Upper bounds for the entropy of volume}

For a smooth diffeomorphism \(F\) preserving smooth probability volume
\(m\) on a closed \(d\)-manifold put
\[
 L_n(x)=\log\max_{0\le j\le d}\left\|\bigwedge\nolimits^j D_x F^n\right\|,
 \qquad a_n=\int L_n\dd m .
\]
The term \(j=0\) is one. Submultiplicativity and invariance give
\(a_{n+k}\le a_n+a_k\). By the singular value formula for exterior
powers, \(L_n\) is the sum of the positive logarithms of the singular
values. The multiplicative ergodic theorem gives almost everywhere
convergence of \(L_n/n\) to the sum of the positive Lyapunov
exponents with multiplicities. The bound
\(0\le L_n/n\le d\log^+\|DF\|_\infty\), dominated convergence
and Pesin's entropy formula~\cite[Theorem~5.1, applied to the inverse]{Pesin} give
\begin{equation}\label{eq:metric}
                      h_m(F)=\inf_{n\ge1}a_n/n .
\end{equation}
The integrals are computable from a smooth name and computable
volume, by integration in a finite smooth partition of unity in
charts. Such a partition is obtained by normalizing a finite sum of
bumps positive on a cover. This proves the upper restriction for
metric entropy, uniformly in parameters. The topological restriction
follows from Theorem~\ref{thm:upper}.

\subsection{Cancellation on rotating fibers}

Let \(Y\) be the unit-roof suspension of the torus automorphism
\[
        C=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
        Y=(\T^2\times\I)/((x,1)\sim(Cx,0)).
\]
Let \(X\) generate the suspension flow \(\Phi\) and let \(\nu\) be
the volume induced by Haar measure times length. The seam is linear
in the torus coordinate with determinant one, so the manifold,
field and volume are computably smooth. Write
\(c=\log((3+\sqrt5)/2)\). Then
\begin{equation}\label{eq:time}
                 \h(\Phi^\tau)=h_\nu(\Phi^\tau)=|\tau|c .
\end{equation}
At time one each height carries the torus automorphism of entropy
\(c\) by the toral entropy formula~\cite{KH}. Topological entropy
scales with time by comparing orbit distances sampled at multiples
of \(|\tau|>0\) with the maximum over the whole time interval, using
uniform continuity for the gaps. Negative times give the same entropy
by invertibility. For metric entropy the derivative over \(n\) steps
crosses the seam \(n\tau+O(1)\) signed times, giving exponents
\(0,\pm|\tau|c\), so \eqref{eq:time} follows from Pesin's formula.

Set \(M_5=\T_z\times\T_\theta\times Y\) and
\(m=dz\,d\theta\,d\nu\). Let \(g:\T\to\R\) be smooth with mean zero
and \(\|g\|_\infty=1\), and put \(b_g=\int_\T |g|\).
For smooth functions \(\alpha,\beta\) on \(\T\), with \(\beta\ge0\),
take the field
\begin{equation}\label{eq:clock}
       \dot z=0,\qquad \dot\theta=\beta(z),\qquad
                   \dot x=\alpha(z)g(\theta)X(x).
\end{equation}
Its divergence for \(m\) is zero, since the angular speed is
independent of \(\theta\) and the multiplier of \(X\) is independent
of \(x\). The field is computably smooth whenever the coefficients are.

\begin{lemma}\label{lem:clock}
For \(K=\{\beta=0\}\) the time-one map \(F\) of \eqref{eq:clock}
satisfies
\begin{equation}\label{eq:clockformulas}
       \h(F)=c\max_{z\in K}|\alpha(z)|,\qquad
       h_m(F)=c b_g\int_K|\alpha(z)|\dd z ,
\end{equation}
with maximum zero if \(K\) is empty.
\end{lemma}
\begin{proof}
Let \(G\) be a periodic primitive of \(g\). On each fixed fiber
\(z\notin K\) the change of coordinates
\[
             (\theta,x)\longmapsto
             \big(\theta,\Phi^{-\alpha(z)G(\theta)/\beta(z)}x\big)
\]
conjugates the flow to rotation times the identity, by
differentiation. This change is used separately on each fiber.
On \(K\), the angle is constant, and the \(Y\)-flow runs with speed
\(\alpha(z)g(\theta)\).

An ergodic measure of the time-one map fixes \(z\) almost surely,
and over \(K\) also fixes \(\theta\). The first formula follows from
\eqref{eq:time} and the variational principle. For the second,
disintegrate volume over \(z\) into invariant probabilities
\(d\theta\,d\nu\), and over \(K\) disintegrate these further over
\(\theta\). Entropy averages over an invariant decomposition by
ergodic decomposition. Applying \eqref{eq:time} gives the integral.
\end{proof}

\subsection{Encoding a height or a length}

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
For \(0<L<1\) rational, fix the circle arc \([0,L]\). If \(a(t)\)
has an upper name and values in \([0,L)\), then the slices
\[
                          K_t=[0,a(t)]
\]
form an effectively closed set relative to \(\T\times P\).
Indeed, enumerate the exterior of the fixed arc and the condition
\(z>a(t)\) in a slightly larger arc chart. Lemma~\ref{lem:zero}
gives a jointly computably smooth \(\beta(z,t)\ge0\) with
\(\{\beta(\cdot,t)=0\}=K_t\).

For topological entropy take \(g(\theta)=\sin(2\pi\theta)\),
\(L=1/4\) and choose a positive integer \(S\) so large that
\(a(t)=u(t)/(cS)<L\) uniformly. Put \(\alpha(z)=Sz\) on the fixed
arc and extend by a cutoff in the larger chart. The maximum in
\eqref{eq:clockformulas} gives \(u(t)\).

For metric entropy fix \(H>\sup u\) as in the theorem, choosing
a rational such \(H\) by compactness if none was specified.
Use a mean-zero function with average absolute value close to one,
for example
\[
         g_j(\theta)=\frac{\tanh(j\sin(2\pi\theta))}{\tanh j},
                   \qquad j=1,2,\ldots .
\]
Translation by \(1/2\) changes its sign, and \(b_{g_j}\to1\) by
dominated convergence. The integrals are computable. Search for
\(j\) and rational \(L<1\) with \(\sup u<H b_{g_j} L\), a strict
compact-cover test. Take
\[
             \alpha\equiv H/c,\qquad
                   a(t)=\frac{u(t)}{H b_{g_j}} .
\]
The integral in \eqref{eq:clockformulas} is now \(u(t)\) after
multiplication by \(c b_{g_j}\). Every \(K_t\) contains zero, even
when its length vanishes, so the topological entropy is identically
\(H\).
\end{proof}

The same spectra and profile statements hold on
\(M_5\times\T^k\) with product volume for every \(k\ge1\).
Take the product with the identity flow, which leaves both
entropies unchanged.

\paragraph{Separating the two entropies.}
Take \(g(\theta)=\sin(2\pi\theta)\). With \(K=[0,a]\) for a
noncomputable \(a\in\Right\cap(0,1/4)\) and \(\alpha(z)=z\) on this
arc, the two entropies are \(ca\) and \(ca^2/\pi\), both noncomputable.
Theorem~\ref{thm:volume} allows noncomputable metric entropy at fixed
computable topological entropy. For the reverse separation, put an
affine rational copy \(E\) of the middle-thirds Cantor set inside
\((0,1/4)\) and let \(a\) be the corresponding image of \(r_W\) in
\eqref{eq:cantor}, using a positive slope. Set \(K=E\cap[0,a]\).
This effectively closed set has measure zero and maximum \(a\).
With \(\alpha(z)=z\) throughout \([0,1/4]\), the entropies are
\(ca\) and zero. Thus either entropy can be noncomputable while
the other is computable on the same manifold with the same volume.

\section{The cost of computing entropy in the critical dimensions}\label{sec:cost}

The algorithm in Section~\ref{sec:applications} searches for
crossings and a cover until the two bounds meet to the desired
accuracy. Could another method be much faster? We construct
area-preserving maps for which the existence of many crossings
is hard to determine and any sufficiently accurate entropy
estimate decides whether they exist.

\subsection{A shear near a separatrix}

The idea of creating small horseshoes by oscillating a separatrix
appears, for example, in the study of tail entropy in~\cite{BLY}.
Slijep\v cevi\'c~\cite{Slijepcevic} gives lower bounds for the
entropy of twist maps in terms of a measure of instability.
Here we need control of the total entropy in the absence of the
perturbation, and a lower bound keeping track separately of the
amplitude and the number of oscillations.

Use angular coordinates of period \(2\pi\) on the two-torus in this
section. A fixed linear rescaling converts these to period one.
Let \(\phi^\tau\) be the flow
\begin{equation}\label{eq:field}
       \dot x=\sin y,\qquad \dot y=-\tfrac12\sin x,\qquad
       e(x,y)=\tfrac12-\cos y-\tfrac12\cos x .
\end{equation}
It preserves area and the energy \(e\). For a smooth periodic \(q\)
and \(0<\delta\le2^{-10}\), write
\[
 K_{\delta q}(x,y)=(x,y+\delta q(x)),\qquad
                 F_{\delta,q}=\phi^1\circ K_{\delta q}.
\]
The reference map \(\phi^1\) has zero entropy. Indeed its regular
level components are circles with translation dynamics in time
coordinates. At a critical value the level consists of equilibria,
separatrix arcs and possibly regular circles, by \eqref{eq:field}.
Points on open separatrix arcs are nonrecurrent. Every ergodic
probability is on a single level, so the claim follows by recurrence
and the variational principle.

\begin{lemma}[Return estimate]\label{lem:return}
Suppose \(|q|\le1\), and
\begin{equation}\label{eq:tail}
 |q(x)|\le 2^{-70}\cos^2(x/2),\qquad 1/4\le x\le 2\pi-1/4 .
\end{equation}
Suppose \([-1/100,1/100]\) contains \(N\ge2\) disjoint closed
intervals on each of which \(q'\ge1\) and \(q\) runs from at most
\(-1/4\) to at least \(1/4\). Then
\[
                       \h(F_{\delta,q})
                  \ge\frac{\log N}{40\log_2(1/\delta)} .
\]
\end{lemma}

Here is the mechanism. One shear, called a kick, sets an energy
just above the critical value at the saddle \((\pi,0)\).
Lower energies take longer to pass the saddle. Choose two levels
whose travel times straddle a common integer \(k\). At step \(k\)
one side of each strip still falls short of a revolution, while
the other has gone farther (Figure~\ref{fig:flight}). For shears
supported in the input arc there are no intermediate kicks.
The small tail in \eqref{eq:tail} allows analytic shears as well.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \begin{scope}[x=.92cm,y=1.36cm]
  \draw[->] (-.15,0)--(6.72,0) node[right] {\(x\)};
  \draw[->] (0,-.03)--(0,2.1) node[above] {\(y\)};
  \draw[black!40,dashed] (6.283,0)--(6.283,1.9);
  \foreach \x/\lab in {0/0,3.14159/\pi,6.28318/2\pi}
   \node[below] at (\x,0) {\(\lab\)};
  \draw[black!60,densely dashed] plot[domain=0:6.283185,samples=101]
     (\x,{rad(acos(sin(28.64789*\x)^2))});
  \foreach \r/\col in {0.024/ink,0.12/rust}{
   \draw[thick,\col] plot[domain=0:6.283185,samples=101]
       (\x,{rad(acos(sin(28.64789*\x)^2-\r))});
   \draw[->,thick,\col] plot[domain=4.1:4.38,samples=7]
       (\x,{rad(acos(sin(28.64789*\x)^2-\r))});
  }
  \fill (3.14159,0) circle (1.6pt);
  \node[rust,above] at (3.14159,.50) {\(r_+\)};
  \node[ink,right] at (3.82,.23) {\(r_-\)};
  \draw[ink,thin] (3.84,.23)--(3.29,.24);
 \end{scope}
 \begin{scope}[xshift=8.45cm]
  \draw[->] (0,0)--(4.35,0) node[right] {\(r\)};
  \draw[->] (0,0)--(0,3) node[above] {\(T(r)\)};
  \draw[black!50,dashed] (0,1.55) node[left,black] {\(k\)}--(4,1.55);
  \draw[thick] plot[domain=.55:4.03,samples=60] (\x,{1.55-1.12*ln(\x/1.7)});
  \foreach \x/\y/\col/\lab in {1.0311/2.11/ink/-,2.8028/.99/rust/+}{
    \draw[\col,densely dotted] (0,\y)--(\x,\y)--(\x,0)
             node[below,\col] {\(r_{\lab}\)};
    \fill[\col] (\x,\y) circle (2pt);
  }
 \end{scope}
\end{tikzpicture}
\caption{Passage near the saddle. Left, two positive energy levels
above the separatrix, with the energy differences exaggerated.
Right, the choice of return times, shown schematically.}
\label{fig:flight}
\end{figure}

\begin{proof}
\emph{Passage time.} Put \(d(x)=\cos^2(x/2)\). On the branch \(0<y<\pi\) of a level
\(0<r\le1/8\), we have \(1-\cos y=r+d(x)\). Thus \(x\) increases
at speed
\[
 w_r(x)=\sqrt{(r+d(x))(2-r-d(x))},\qquad
 S_r(x)=\int_0^x\frac{du}{w_r(u)},\qquad T(r)=S_r(2\pi).
\]
Here \(x\) is lifted to the line. We will use
\begin{equation}\label{eq:period}
 \frac{1}{10r}\le -T'(r),\qquad
 \int_0^{2\pi}\left|\partial_r(1/w_r)\right|\,dx\le\frac8r
                     \qquad (0<r\le2^{-10}).
\end{equation}
Indeed, with \(z=x-\pi\),
\(z^2/\pi^2\le d(x)\le z^2/4\) for \(|z|\le\pi\).
The integrand for \(-T'(r)\) is \((1-r-d)/w_r^3\).
Its absolute integral is bounded by
\[
 (8/7)^{3/2}\int_\R(r+z^2/\pi^2)^{-3/2}\,dz
       =(8/7)^{3/2}2\pi/r<8/r .
\]
On \(|z|\le\sqrt r\) the numerator is at least \(0.99\) and
\(w_r^2\le 5r/2\). The negative part, supported where \(r+d>1\),
has integral at most \(2\pi r(8/7)^{3/2}\). This proves
\eqref{eq:period}. In particular \(T(r)\to\infty\) and
\(T(r)\le 256+8\log(1/r)\), using \(T(2^{-10})<256\).

Set \(r_0=\delta/64\) and \(k=\lceil T(r_0)\rceil+1\).
There are unique \(r_-<r_+\) below \(r_0\) with
\begin{equation}\label{eq:window}
 T(r_-)=k+1/10,\qquad T(r_+)=k-1/10,\qquad
 2^{-40}\delta<r_-<r_+<\delta/64 .
\end{equation}
In fact \(T(2^{-40}\delta)-T(r_0)\ge34\log(2)/10>2.1\).
The upper bound on \(T\) gives \(k\le40\log_2(1/\delta)\).

\emph{The first kick.} Use the rectangle
\[
         D=\{|x|\le 1/5,\ |e|\le\delta/16,\ 0<y<\pi\}
\]
in coordinates \((x,e)\), with \(e\) vertical.
On each specified interval in \(x\), and for every allowed initial
\(e\), the post-kick energy
\[
            R(x,e)=e+\cos y-\cos(y+\delta q(x))
\]
crosses \([r_-,r_+]\) strictly increasingly. Indeed
\(y\) is within \(1/100\) of \(\pi/2\) in the small input intervals,
and \(|\partial_x y|=|\sin x|/(2\sin y)<1/100\) at fixed \(e\).
Thus the endpoint changes in energy have opposite signs and magnitude
greater than \(\delta/5\), while
\[
 \partial_x R=\delta q'(x)\sin(y+\delta q(x))
       +(\sin(y+\delta q(x))-\sin y)\partial_x y>0.
\]
The sets \(r_-\le R(x,e)\le r_+\) form \(N\) disjoint vertical
strips with continuous sides spanning \(D\).

\emph{Intermediate kicks.} Fix a point in one strip, put \(r=R(x_0,e_0)\) and
\(\eta=2^{-60}\delta\). Let \(x_j\) be its lifted horizontal
coordinate after \(j\) steps. During flight, between kicks, the
energy is constant. We claim that through the end of step \(k\) all
flight energies belong to \([r-\eta,r+\eta]\), and that
\begin{equation}\label{eq:phase}
                 |S_r(x_j)-S_r(x_0)-j|<1/1000
                          \qquad(1\le j\le k).
\end{equation}

To verify this, suppose the energy condition and the upper branch
hold through the flight ending at time \(j\le k\). Up to any distance
\(4\pi\) traveled, the difference between actual time and elapsed
\(S_r\) is bounded by
\[
 \int_{r-\eta}^{r+\eta}
   \int_{x_0}^{x_0+4\pi}|\partial_a(1/w_a(u))|\,du\,da
         \le 16\log\frac{r+\eta}{r-\eta}<1/1000 .
\]
This compares the piecewise constant energies on disjoint intervals
of the increasing coordinate \(x\). The distance \(4\pi\) would
take at least \(2T(r)-1/1000>k\), proving \eqref{eq:phase}.
Since \(|S_r(x_0)|<0.011\) and \(|T(r)-k|\le0.1\), for
\(1\le j<k\) we have
\[
                         1/4<x_j<2\pi-1/4 .
\]
Here the time spent within \(1/4\) of either endpoint on its inside
is less than \(0.26\), directly from \(w_r\).

For a flight of energy \(a\) in the stated range,
\[
 \left|\frac{d}{d\tau}\log\sin y\right|
       \le\frac{|\sin x|}{2w_a(x)}\le 2,\qquad
              d(x)\le(8/7)w_a(x)^2 .
\]
Consequently \(d(x_i)\le(8/7)\exp(2)(x_i-x_{i-1})\) at the end
of each unit flight, by integrating its speed and using \(w_a\le1\).
For \(j<k\) this bounds \(\sum_{i=1}^j d(x_i)<128\).
The total absolute change of energy in kicks at times \(1,\ldots,j\)
is therefore at most \(128\cdot 2^{-70}\delta<\eta\).
Each kick stays on the upper branch since its angular size is at
most \(2^{-70}\delta\) and the pre-kick sine is at least
\(\sqrt{(7/8)(r-\eta)}\). Starting with the first flight, induction
proves the claim. The summation, in place of a bound proportional
to \(k\), is important as \(\delta\) tends to zero.

\emph{The return.}
At time \(k\) the vertical coordinate is in \((0,\delta/16)\).
By periodicity of the speed,
\[
             S_r(x_k-2\pi)=S_r(x_0)+k-T(r)+E,\qquad |E|<0.001 .
\]
The absolute value is less than \(0.112\), so
\(|x_k-2\pi|<1/5\), since \(w_r\le1\).
On the side \(r=r_-\) the right side is less than \(-0.088\),
and on \(r=r_+\) it exceeds \(0.088\).
Since \(|S_r(\pm1/100)|<0.011\), the two sides map strictly
past the entire band \(|x|\le1/100\) in opposite directions.
Rescaling the rectangle affinely to a square gives exactly
\eqref{eq:cross}. Now \eqref{eq:mapbound} gives
\(\h(F_{\delta,q})\ge(\log N)/k\), proving Lemma~\ref{lem:return}.
\end{proof}

\subsection{Precision of a real parameter}

\begin{proof}[Proof of Theorem~\ref{thm:cost}(1)]
Use \(F_t=\phi^1\circ K_{tq}\) with
\[
               q(x)=\sin(Jx)\cos^{2J}(x/2),\qquad J=2^{17}.
\]
This is a trigonometric polynomial. On the arc of
\eqref{eq:tail}, \(d(x)\le 1-\sin^2(1/8)\le1-1/256\), so
\(d^{J-1}<2^{-70}\). For \(i=0,1\), the intervals
\(|Jx-2\pi i|\le1/2\) lie in \([-7/J,7/J]\).
On both, \(d^J\ge1-49/(4J)\) and
\(|(d^J)'|\le 7/2\). Hence the two intervals satisfy the crossing
hypotheses. Lemma~\ref{lem:return} gives the bound. Analyticity
follows from analytic dependence for the fixed flow. Polynomial-time
evaluation is detailed in Appendix~\ref{sec:evaluation}.

On the all-zero name of \(0\), let \(p_*\) be the largest precision
requested for output error \(2^{-n}\). Take
\(m=\lfloor 2^n/200\rfloor\) for large \(n\). If \(p_*\le m\),
all answers are also legitimate for \(t=2^{-m}\). Its entropy exceeds
\(2\cdot 2^{-n}\), so the two valid output intervals are disjoint.
Thus \(p_*>m\).
\end{proof}

\subsection{Encoding a search in a smooth family}

We next allow the algorithm to read the parameter in full. We use
the following functions both to encode a search and to estimate how
many local observations one needs to detect an oscillation.

Fix a smooth cutoff \(W:\R\to[0,1]\), supported on \([0,1]\) and
equal to one on \([1/4,3/4]\). Take the explicit cutoff of
Appendix~\ref{sec:evaluation}. Divide \([0,2^{-7}]\) into \(2^\ell\)
cells of equal length. For \(0\le j<2^\ell\) put
\begin{equation}\label{eq:packet}
 v=2^{\ell+7}x-j,\qquad
 Q_{\ell j}(x)=W(v)\sin(2\pi\cdot 2^{\ell+2}v),\qquad
 \delta_\ell=2^{-(\ell+4)^2}.
\end{equation}
Use this formula for \(-\pi\le x\le\pi\) and extend periodically.
The function is supported in cell \(j\). In its middle half the
sine completes \(2^{\ell+1}\) periods, giving at least \(2^\ell\)
disjoint rising crossings from \(-1/2\) to \(1/2\) with slope
exceeding one. For any set \(A\) of cell indices put
\(q_A=\sum_{j\in A}Q_{\ell j}\). Since the interiors are disjoint,
\(|q_A|\le1\). Lemma~\ref{lem:return} and the reference dynamics give
the dichotomy
\begin{equation}\label{eq:gap}
 \begin{aligned}
   \h(F_{\delta_\ell,q_A})&=0 &&(A=\varnothing),\\
   \h(F_{\delta_\ell,q_A})&\ge
    \frac{\ell\log 2}{40(\ell+4)^2}>\frac{1}{2000\ell}
          &&(A\ne\varnothing,\ \ell\ge1).
 \end{aligned}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cost}(2)]
Use a binary encoding in which a word \(w\) of length \(m\ge1\)
specifies a nondeterministic machine with two choices per step,
an input, and optional padding. For example, give self-delimiting
descriptions of the machine and input and ignore trailing padding.
The encoding of a fixed machine and a length-\(d\) input needs
\(O(d+1)\) bits before padding. Invalid descriptions reject.
Add a bit \(a\) and put
\[
           \ell=\ell(m,a)=
                \begin{cases}
                  m & a=0,\\
                  2^m & a=1.
                \end{cases}
\]
Let \(A(w,a)\) be the set of strings of \(\ell\) choices making
the machine accept within \(\ell\) steps, ignoring unused choices.
Identify a choice string with its binary integer \(j\), allowing
leading zeros. A given \(j\) is tested by deterministic universal
simulation in time polynomial in \(m+\ell\).

To place all inputs in one parameter interval, divide
\([2^{-m},2^{1-m}]\) into \(2^{m+1}\) cells of equal length.
Use cell \(2i(w)+a\), numbered from zero, where \(i(w)\) is the
integer represented by \(w\). On this cell let
\begin{equation}\label{eq:family}
 \begin{aligned}
  u&=2^{2m+1}(s-2^{-m})-2i(w)-a,\\
  B(s,x)&=W(u)\,\delta_\ell
                 \sum_{j\in A(w,a)}Q_{\ell j}(x),\\
  G_s&=\phi^1\circ K_{B(s,\cdot)},\qquad K_B(x,y)=(x,y+B(x)).
 \end{aligned}
\end{equation}
Put \(B=0\) at \(s=0\) and outside \([0,1]\). This defines a
single family. In particular the machine in \(w\) is data for a
fixed evaluation algorithm. The cutoff gives flat matching along
cell boundaries. Each mixed derivative of total order \(r\) of
\(B\) has size at most
\begin{equation}\label{eq:jetbound}
           2^{-(\ell+4)^2+C\ell r+C(r+1)\log_2(r+2)} .
\end{equation}
Indeed only one term can be active, \(m\le\ell\), and the cutoff
derivatives are bounded by \(C_0^{r+1}(r!)^2\).
For fixed order this decays faster than any power of \(2^{-m}\).
Hence \(B\) extends smoothly with all derivatives zero at the
accumulation point \(s=0\). Maximizing in \(\ell\) gives bounds
\(2^{O((r+1)^2)}\). To evaluate at precision \(2^{-p}\) we can skip
even the single simulation when the bound in \eqref{eq:jetbound}
is sufficiently small. Otherwise \(\ell\) is polynomially bounded
in \(p+r+1\). Appendix~\ref{sec:evaluation} gives the full bit
estimates.

The center \(s_{w,a}\) of the designated parameter cell is dyadic
with \(2m+2\) fractional places in lowest terms. There \(W(u)=1\).
Take
\[
                         n=\lceil\log_2\ell\rceil+14.
\]
By \eqref{eq:gap} rejection gives entropy zero and acceptance gives
entropy greater than \(1/(2000\ell)>4\cdot2^{-n}\).

For any language in \(\mathrm{NP}\), fix a machine deciding it in
nondeterministic polynomial time. Pad \(w\) to a polynomial length
\(m\) at least its time bound and use \(a=0\). Since \(m\le2^{\lceil\log_2 m\rceil}<2m\),
we have \(2^n=\Theta(m)=\Theta(\operatorname{len}(s_{w,0}))\). For a language in \(\mathrm{NEXP}\)
with time bound \(2^{P(d)}\) on inputs of length \(d\), use \(a=1\)
and pad to polynomial length \(m\ge P(d)\). Both the parameter and
the unary precision \(n=m+14\) are produced in polynomial time.
The reduction never writes down the \(2^m\) choices.

For the quantitative time bound take, by the deterministic time
hierarchy theorem, a language decidable in time \(2^d\) but not in
time \(2^{d/2}\). Encoding its fixed machine in the second reduction
uses \(m=O(d)\) bits, so \(n\le C d\) for large \(d\). If the
approximation algorithm took fewer than \(2^{n/(3C)}\) steps on
all but finitely many of these inputs, the reduction and comparison
would decide the language in time \(O(2^{d/2})\).
\end{proof}

\subsection{Local queries and autonomous flows}

The same construction gives an unconditional lower bound in terms
of \(1/\eps\) when access is local. A query may return the entire
germ at a point, identifying functions which agree on a neighborhood
of that point.

\begin{corollary}\label{cor:queries}
On a class of computably smooth area-preserving torus diffeomorphisms
with common bounds \(\|D^r F^{\pm1}\|_\infty\le2^{C(r+1)^2}\)
for \(r\ge1\), computing entropy to absolute error \(\eps\) requires
\(2^{\Omega(1/\eps)}\) local queries in the worst case. A query
can specify either \(F\) or its inverse. The bound also holds for
randomized algorithms with success probability at least \(2/3\).
\end{corollary}

\begin{proof}
Use \(\phi^1\) and all single-cell maps from \eqref{eq:gap}.
The derivative bounds are proved in Appendix~\ref{sec:evaluation}.
A forward query on the unperturbed transcript can distinguish at most
two possible cells at a given level \(\ell\), including a possible
cell boundary. An inverse query has the same property by first
applying \(\phi^{-1}\) to the query point. Outside the closed cell the
germs agree exactly, even if the query asks for every derivative.
This argument even allows the algorithm to know \(\ell\).

Take \(\ell=\lfloor 1/(8000\eps)\rfloor\) for small \(\eps\).
Couple the runs on the reference map and a uniformly random single-cell
map with the same random bits. With at most \(D\) queries on the
reference transcript the probability of seeing any difference is
at most \(2D/2^\ell\). The two valid answer intervals are disjoint
by \eqref{eq:gap}. If each run is correct with probability at least
\(2/3\), the probability of different outputs is at least \(1/3\).
Thus \(D\ge 2^\ell/6\). The same argument works with the expected
number of queries on the reference input in place of \(D\).
\end{proof}

\begin{corollary}\label{cor:costflow}
The lower bounds of Theorem~\ref{thm:cost}(2) and
Corollary~\ref{cor:queries} hold for smooth nonsingular
volume-preserving vector fields on the three-torus, with derivative
access to the field. The precision bound of
Theorem~\ref{thm:cost}(1) holds for a smooth field
depending affinely on the parameter.
\end{corollary}

\begin{proof}
As in Section~\ref{sec:realization}, we suspend the maps.
Let \(X\) be the field of \eqref{eq:field} and \(B(x)\) the
chosen shear displacement, suppressing any parameter. On
\(\T\times(\R/2\pi\Z)^2\) use
\[
           \dot z=1,\qquad
           (\dot x,\dot y)=a(z)(0,B(x))+b(z)X(x,y),
\]
where \(a,b\) are smooth nonnegative functions of integral one
supported in disjoint successive subintervals of \((0,1)\).
Use rescaled derivatives of the step \(U\) of
Appendix~\ref{sec:evaluation}. The field has zero divergence, and
the phase-zero return is \(\phi^1\circ K_B\). The time-one map
fixes the phase and on each phase fiber is conjugate to this return
by the intervening flow. The variational principle, applied to
ergodic measures which fix the phase, gives the same entropy.
Evaluation of the field uses only the shear and fixed functions,
and one field germ involves at most one spatial location for the
shear. The query and time bounds therefore transfer.
\end{proof}

\clearpage
\section{Counting orbit segments for the standard family}\label{sec:standard}

Return to the period-one torus. The preceding construction hides
entropy in a small region of phase space. For \(S_{k,V}\) the
periodic forcing is fixed. We will count oscillations of \(kV\)
across integer levels. Each monotone passage gives a possible
symbol for a lower bound. For the upper bound we have to count
solutions even near a critical point where inverse branches meet.

\subsection{Cyclic words give a lower bound}

Take \(k=K>0\), replacing \(V\) by \(-V\) if necessary. Write
an orbit as \((x_i,x_{i+1})\), choosing representatives in
\(I=[a,a+1]\). They satisfy
\begin{equation}\label{eq:boundary}
             K V(x_i)-n_i+2x_i-x_{i-1}-x_{i+1}=0,
                        \qquad n_i\in\Z .
\end{equation}
Cut the period at a critical point \(a\), and divide \(I\) at
the remaining critical points. These are finite in number by
analyticity. On each interval \(J\) take as symbols the pairs
\((J,n)\) for which the left side of \eqref{eq:boundary} has
strictly opposite signs at the two ends of \(J\), uniformly for
both neighbors in \(I\). Since the coupling has size at most two,
all integers more than two units inside \(KV(J)\) qualify. The
number of such integers, summed over the intervals, differs from
\(K\int_0^1|V'(x)|\,dx\) by a bounded amount depending on \(V\).

Any cyclic word of length \(m\) in the symbols gives a periodic
orbit. On the product of its intervals let \(R_i\) be the left
side of \eqref{eq:boundary}, with cyclic indices, multiplied by a
sign so that it is negative on the left face and positive on the
right. Replace each \(x_i\) by \(x_i-R_i\) projected to the
corresponding closed interval. Brouwer's fixed point theorem applies
to these simultaneous updates. The face signs exclude fixed points
on the boundary, so at a fixed point all residuals vanish.

For fixed \(K\), the coordinates of all such solutions are bounded
away from the interval endpoints, uniformly in \(m\). This follows
from the strict face tests by compactness of the neighbor ranges
and finiteness of the alphabet. Thus two sufficiently close orbit
segments of length \(m\) have the same intervals and close real
lifts at every index. Their integers agree by uniform continuity in
\eqref{eq:boundary}, including at the cyclic seam. Distinct words
therefore give uniformly separated points. The logarithm of the
alphabet size is a lower bound on entropy whenever the alphabet
is nonempty.

For the sine, take \(I=[-1/4,3/4]\). At its left endpoint, midpoint
and right endpoint the coupling \(2x_i-x_{i-1}-x_{i+1}\) ranges,
respectively, over \([-2,0]\), \([-1,1]\) and \([0,2]\).
Thus we may use
\[
       -K<n<K-1\quad\text{on the first half},\qquad
       -K+2<n<K-1\quad\text{on the second}.
\]
This gives \(4\lceil K\rceil-6\) symbols for \(K\ge5\).
Translation of both coordinates by \(1/2\) conjugates the two
signs of \(k\). This proves the lower bounds in
Theorem~\ref{thm:standard}.

\subsection{An upper bound from two fixed endpoints}

The key change is to prescribe \(x_0,x_m\) instead of imposing
periodicity. We count only nonsingular solutions, meaning that
the derivative in the \(m-1\) internal variables is invertible.

\begin{lemma}\label{lem:grid}
If for each \(m\ge1\) and each fixed pair \(x_0,x_m\in I\)
there are at most \(D^{m-1}\) nonsingular solutions in \(I^{m-1}\)
of \eqref{eq:boundary} for \(1\le i<m\), summed over all integer
words, then \(\h(S_{k,V})\le\log D\) for \(D\ge1\).
\end{lemma}
\begin{proof}
For each \(0\le i\le N\) choose \(L\) cuts of mesh at most \(2/L\)
on the \(x_i\)-circle. In the initial torus each level curve
\(x_i=\text{constant}\) is an embedded circle since \(S_{k,V}\)
is a diffeomorphism. By Sard's theorem applied to the finitely many
maps \((x_i,x_j)\), the cuts may be chosen so that all intersections
for distinct times are transverse.

Consider two levels with \(m=j-i>0\), starting the orbit at time
\(i\). For \(m=1\) they fix a single point. For \(m>1\), transversality
means that varying \(x_1\) at fixed \(x_0\) changes \(x_m\) to first
order. Equivalently, the linearized recurrence has no nonzero
solution with both endpoints zero, since a variation is determined
by its first two entries. Thus the number of intersections is at
most \(D^{m-1}\). Counting both copies of a point on a lift
boundary only increases the bound.

Adding a circle with \(b\) intersection points increases the number
of complementary regions by at most \(1+b\), by cutting along its
arcs. The complement of the grid therefore has at most
\[
                  1+(N+1)L+(N+1)^2 L^2 D^{N-1}
\]
components. Their closures cover the torus. On each closure every
\(x_i\) lies in one closed grid interval, so its orbit diameter
through the first \(N\) iterates is at most \(2/L\) in the maximum
metric. First let \(N\) and then \(L\) tend to infinity.
\end{proof}

\paragraph{Turning off the coupling.}
Complexify the internal variables of \eqref{eq:boundary}.
For each possible integer \(n\) take a bounded open
set \(U_n\subset\mathbb C\) containing every real coordinate
that occurs with that label. Assume \(V\) holomorphic near its
closure. Multiply the coupling by \(\tau\in[0,1]\). If the system
has no zero on the boundary of \(\prod_i U_{n_i}\) throughout
the homotopy, we may use
\begin{equation}\label{eq:degree}
          D=\sum_n d_n,\qquad
          d_n=\#\{z\in U_n:KV(z)=n\}
\end{equation}
in Lemma~\ref{lem:grid}, counting multiplicities and increasing
\(D\) to one if necessary.

Indeed the Brouwer degree at zero is constant along the homotopy.
At zero coupling it is \(\prod_i d_{n_i}\), by the argument
principle in each coordinate. At full coupling the real Jacobian
determinant at any nonsingular solution is the squared modulus of
the complex Jacobian determinant. Every finite list of nonsingular
solutions persists for all sufficiently small regular target values,
where all signs are positive. Thus the product bounds the number
of nonsingular solutions even in the presence of singular ones.
Summing the products over the words gives \eqref{eq:degree}.

\subsection{Uniform control near critical values}

\paragraph{The sine family.} Take \(V(x)=\sin(2\pi x)\), \(k=K\ge5\)
and \(I=[-1/4,3/4]\). The only possible labels lie in \([-K-2,K+2]\).
Use rectangles of imaginary height \(|\Im z|<1\), with real intervals
\[
 \begin{array}{ccl}
 (-1/4,3/4)  &\text{if}& n>-K+4,\\
 (-3/4,5/4)  &\text{if}& n\le -K+4 .
 \end{array}
\]
On the vertical faces the sine is real and at most \(-1\)
in the first case, at least \(1\) in the second. The real part of
the coupling has absolute value at most four everywhere on these
products. Thus in either case the real part of the equation excludes
a boundary zero, since in the second case \(K-n\ge 2K-4>4\).
This also excludes the two real endpoints of \(I\) for labels of
the first kind. On horizontal faces \(|\sin(2\pi z)|\ge\sinh(2\pi)\),
whereas the coupling has modulus at most \(4\sqrt2\).
This verifies the homotopy condition for every word length.

There are two roots per period counted with multiplicity, by
writing the sine equation as a quadratic in \(\exp(2\pi i z)\).
All have imaginary part of magnitude less than one by the same
sine bound. Hence the counts per label are two and four respectively.
There are at most \(2K+5\) labels and at most seven of the second
kind. Hence \(D\le 2(2K+5)+2\cdot7=4K+24\), proving
\eqref{eq:std}. To compute the estimate from the introduction,
reduce the argument of the logarithm by powers of two to \(1\le y<2\).
Use the odd power series for \(2\operatorname{arctanh}((y-1)/(y+1))\)
and for \(\log 2=2\operatorname{arctanh}(1/3)\). Both have
geometrically decreasing tails with rational arguments of magnitude
at most \(1/3\), giving the stated polynomial bit cost.

\paragraph{General analytic forcing.} Return to the interval \(I\)
cut at a critical point of \(V\). Take a closed complex rectangle
surrounding \(I\), with real and imaginary margins smaller than \(1/4\), in
which all critical points of the holomorphic extension are real
and lie in \(I\). Such margins exist by isolation of the zeros
of \(V'\). On the rectangle the complex coupling in
\eqref{eq:boundary} has modulus less than eight.
For each integer \(n\) take the union \(U_n\) of the components of
\[
                        |K V(z)-n|<8
\]
in the rectangle interior that meet \(I\).
For large \(K\) their closures are interior to the rectangle.
Indeed the diameters of these components go uniformly to zero.
Otherwise a subsequential Hausdorff limit of their compact connected
closures, also taking a limit of the bounded values \(n/K\),
would be a nontrivial connected subset of a finite fiber of \(V\).
We may therefore use the degree bound, as the boundary has
\(|KV-n|=8\) and every real solution is included.

If \(n\) is farther than eight from every scaled real critical value,
each selected component maps properly by \(KV\) onto the disk
of radius eight about \(n\), without critical points. Properness
follows from the boundary equality. A connected covering of the
disk is one-sheeted. Conjugation preserves the component since it
meets \(I\), so its unique root is real. It lies in \(I\), because
a real point in \(I\) can be continued to the root by lifting a
straight real segment, and both endpoints of \(I\) are excluded
by their critical values. Consequently \(d_n\) counts exactly the
real preimages in the period interval for these labels.

There are \(O_V(1)\) exceptional integers. Their counts are uniformly
bounded, since the numbers of roots of \(V(z)=b\) in the rectangle
are uniformly bounded for \(b\) in a compact interval. To see this
take any convergent sequence of values, isolate the finitely many
roots for the limiting value by disjoint disks in the extension
domain, and use the argument principle on the disks and compactness
outside them. Thus the sum of the counts differs by \(O_V(1)\) from
the sum of the integer counts over monotone ranges, which is
\(K\int_0^1 |V'|+O_V(1)\). This proves \eqref{eq:variation}.

\paragraph{A numerical example.}
For \(K=10^6\), the two bounds in \eqref{eq:std} give
\[
     15.201803419 < \log(3\,999\,994)
         \le \h(S_k) \le \log(4\,000\,024) < 15.201810920 .
\]
For instance, take the first 16 terms of each doubled series
above, bounding each tail by \(9^{-16}\) before multiplication
by the range reduction exponent. These are rational comparisons.
The interval width here comes mainly from the orbit count.
At a fixed parameter a sharper error eventually requires more
dynamical information.

\clearpage
\appendix
\section{Evaluating the maps in Theorem~\ref{thm:cost}}\label{sec:evaluation}

We prove the evaluation claims of Theorem~\ref{thm:cost} and
Corollaries~\ref{cor:queries} and~\ref{cor:costflow}. We use
Taylor polynomials truncated at total degree \(r\) (jets).
Their coefficients are the mixed partial derivatives divided by
the corresponding multi-index factorials. In fixed dimension the
number of entries is polynomial in \(r\), as are the numbers of
arithmetic operations needed for multiplication and composition.

\paragraph{Cutoffs.}
With \(E\) from Lemma~\ref{lem:zero}, take the smooth step
\(U(v)=E(v)/(E(v)+E(1-v))\) on \([0,1]\),
extended by its constant end values, and put
\(W(v)=U(4v)U(4-4v)\).
Cauchy's bound on the circle of radius \(v/2\) gives
\[
              |E^{(j)}(v)|\le j!(2/v)^j e^{-1/(5v)} .
\]
Thus \(\|E^{(j)}\|\le C^{j+1}(j!)^2\) on \([0,1]\), and
\(E(v)+E(1-v)\ge e^{-2}\) there. Products and reciprocals with this
fixed positive lower bound preserve bounds of this form, with larger
constants. Indeed, for a reciprocal, differentiate the identity
\(f(1/f)=1\) and divide by \((j!)^2\). The factors from the product
rule are \(1/\binom ji\le1\), so induction with a larger geometric
base bounds the resulting convolution.

Derivatives through order \(r\) to error \(2^{-p}\) at a dyadic
argument take time polynomial in its length and \(p+r+1\). For \(v^{-1}\) larger than
\(C(p+r+1)^2\), with a sufficiently large absolute \(C\), the Cauchy
bound permits replacing the whole jet of \(E\) by zero to the
working precision. Otherwise one evaluates the Taylor jet of
\(\exp(-1/v)\) by truncated polynomial arithmetic, with reciprocal
and exponential series. The nonconstant coefficients are rational
multiples of the constant exponential value, with polynomial bit
length from the geometric expansion of \(1/(v+z)\) and the factorials
through order \(r\). For the reciprocal in \(U\) the constant term
of the denominator is bounded below as above. More explicitly, its
jet is a geometric sum through degree \(r\) in the nonconstant part
divided by the constant part. Thus all losses in the jet arithmetic
are at most polynomially many bits. The same reasoning applies to
sine, with ordinary argument reduction.

\paragraph{Which computations are visible at precision \(p\)?}
Estimate~\eqref{eq:jetbound} follows by applying the cutoff bound
to \eqref{eq:packet} and \eqref{eq:family}. The inverse parameter
width is \(2^{2m+1}\), the inverse spatial width is \(2^{\ell+7}\),
and the spatial frequency is \(2^{2\ell+9}\). The constant in
\eqref{eq:jetbound} can therefore be fixed explicitly by increasing
the constants in the cutoff bounds. In particular for a sufficiently
large fixed integer \(C_1\), if
\[
                        \ell>C_1(p+r+1)
\]
then the bound is smaller than \(2^{-p-3}\).

For evaluation of \(B\), first approximate \(s,x\) by dyadics to
\(p+C_2(r+2)^2\) fractional places. The uniform next derivative
bound obtained from \eqref{eq:jetbound} makes the rounding error
at most \(2^{-p-3}\) even across cell boundaries. Use, for example,
the lift \([-2,5]\) for \(x\), which covers a full period and
contains the support near zero with no other copy. A nonzero
dyadic \(s\) of this precision in \((0,1]\) gives a parameter
address \(w,a\) of polynomial length by binary shifts. At a boundary
the jet is zero. We can compare the binary integer \(\ell\) to the
cutoff above before trying to locate a spatial cell.

If the computation is retained, determining the single spatial
index \(j\) takes polynomial time, since now its bit length is at
most \(C_1(p+r+1)\). Decide membership in \(A(w,a)\) along just
this one path. In the accepting case the jet of the corresponding
product in \eqref{eq:family} uses scale factors with polynomial bit
length. The sine argument is \(2\pi\) times a dyadic, so one can
reduce it modulo a period exactly before multiplying by \(2\pi\).
The derivative bounds give polynomial guard precision in the
products. This proves the claimed cost for the shear and its inverse,
which uses \(-B\). The same estimates apply to one occupied spatial
cell with no parameter cutoff in Corollary~\ref{cor:queries}.
The fixed trigonometric polynomial of Theorem~\ref{thm:cost}(1)
requires only the elementary sine and cosine computations.

\paragraph{The fixed flow.}
For clarity, the time-one map of \eqref{eq:field} and its inverse
require only polynomial-time Taylor arithmetic. Adjoin
\((\sin x,\cos x,\sin y,\cos y)\) as four state variables. Their
equations and those for \(x,y\) are polynomial of degree at most
two, with rational coefficients. On a fixed complex neighborhood
of the bounded real trajectories these polynomials and their first
derivatives have fixed bounds. Picard contraction on a sufficiently
small complex time disk gives a bounded analytic solution also
for initial values in a fixed complex polydisk. Choose a constant
number of rational time steps so that each step is at most half
the disk radius, in either direction.

On one step the time series truncated after \(M\) terms has uniform
error \(O(2^{-M})\) on the smaller initial polydisk. Cauchy's estimate
bounds its initial derivatives through order \(r\) by the same
error times \(r!C_4^{r+1}\). The coefficients result from polynomial
convolutions and division by the successive time indices. At rational
initial data they can be obtained exactly as truncated jets in the
initial variables. Indeed the coefficient of time degree \(i\) has
degree at most \(i+1\) in the initial data and denominator dividing
\(2^i i!\) before evaluation, by induction in the quadratic recurrence.
There are polynomially many monomials in fixed dimension. Denominators
after rational substitution have polynomial bit length, as do the
numerators by the analytic bounds or the same recurrence.
Consequently \(M=O(p+(r+1)^2)\) suffices for one step at precision
\(p\), with polynomial bit cost.

Composition through a fixed number of steps, including the initial
trigonometric functions and a shear, preserves polynomial cost
and derivative bounds \(2^{O((r+1)^2)}\). In the chain rule each
product uses inner derivative orders summing to \(r\), so the sum of
their squares is at most \(r^2\), with at most \(2^{O(r\log(r+2))}\)
terms. These bounds also give polynomial guard precision by varying
one factor at a time and using the next derivative for argument
errors. One performs the compositions by truncated jets in fixed
dimension, avoiding enumeration of the chain rule terms.

\clearpage
\phantomsection

\end{document}